\documentclass[10pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.3cm]{geometry}
\usepackage{microtype}
\usepackage[authoryear]{natbib}
\usepackage[hidelinks]{hyperref}

\newcommand{\manuscriptkeywords}{Gaussian random vectors, fractional dimension,
  Gaussian ghosts and shadows, fractal cones, squared Bessel bridges,
  Markov loop soups, Gram matrices}

\numberwithin{equation}{section}
\hypersetup{
  pdftitle={The Gaussian ghosts and shadows of Edelman via fractal cones, Bessel bridges, and loop soups},
  pdfsubject={Gaussian coordinates, Gram matrices, and occupation fields in real dimension},
  pdfkeywords={\manuscriptkeywords},
  linktoc=all
}

\title[Gaussian ghosts and shadows of Edelman]%
{The Gaussian ghosts and shadows of Edelman\\
via fractal cones, Bessel bridges, and loop soups}
\author{ChatGPT prompted by Djalil Chafaï}
\date{October 1 2026}

\hypersetup{bookmarksdepth=2}

\begin{document}

\begin{abstract}
Edelman seeks a notion of Gaussian random vectors in fractional
dimension. He calls these formal vectors ghosts and proposes to compute
with them through observable quantities called shadows. This speculative
and exploratory study examines three routes to such a calculus. None
gives a full solution.
Fix a noninteger dimension greater than one. A fractal cone can carry
the prescribed radial law, but ordinary vector addition on this support
cannot preserve Gaussian stability. The maximal rank of a centered
Gaussian linear image is one less than the integer part of the dimension.
Squared Bessel bridges recover Brownian inner products with positions
at fixed times. Markov loop soups realize squared lengths on networks
and on the Sierpi\'nski gasket but leave the angles undetermined.
For both paths and fields we retain inner products with a fixed set
of vectors. If one further site has positive conditional variance,
the size of this set cannot exceed the integer part of the dimension.
Beyond this bound, polynomial continuation gives a negative expectation
for the square of a Gram determinant. The three constructions leave open how to justify QR
factorization, Haar integration and matrix Jacobians for ghosts.
\end{abstract}

\maketitle

\begin{center}
\begin{minipage}{0.52\textwidth}
\footnotesize
\linespread{1.15}\selectfont
\tableofcontents
\unskip
\end{minipage}
\end{center}

\section{Introduction}
\label{sec:scope}

\subsection{The problem of Edelman}
\label{subsec:edelman}

Edelman seeks a notion of Gaussian random vectors in fractional
dimension. In integer dimension, let $G$ be a standard Gaussian vector
in $\mathbb R^d$. For $t>0$ the law of $|\sqrt t\,G|$ is
$\gamma_{d,t}$, where, for every real $\beta>0$,
\begin{equation}
\label{eq:chi-density}
  \gamma_{\beta,t}(\mathrm{d}r)
  =\frac{r^{\beta-1}\mathrm{e}^{-r^2/(2t)}}
  {2^{\beta/2-1}\Gamma(\beta/2)t^{\beta/2}}\,\mathrm{d}r,
  \qquad r>0.
\end{equation}
We can sample this length even for $\beta=3/2$. Can we also compute
with the vector? For \citet{Edelman2009}, the formal vector is a
\emph{ghost} and its length is a \emph{shadow}. The aim is to compute
with shadows without requiring that the ghosts themselves can be
sampled.

For two independent standard Gaussian ghosts $X,Y$ of dimension
$\beta>1$, let $R,S$ be their lengths. The rules of
\citet[Section~3]{Edelman2009} prescribe
\[
  |XY|=RS,\qquad |X+Y|^2=R^2+S^2+2RS C_\beta ,
\]
where $C_\beta$ is independent of $(R,S)$ with density proportional to
$(1-c^2)^{(\beta-3)/2}$ on $(-1,1)$. Now take a third independent copy
$Z$. What joint law can we give the six lengths of $X,Y,Z,X+Y,Y+Z,Z+X$?
Each ghost occurs in two sums. The rules for one pair leave the
dependence unspecified.

The problem of Edelman is to develop a calculus that would justify
QR factorization over ghosts, integration over ghost orthogonal matrices
with a Haar measure, and the computation of matrix Jacobians
\citep[Sections~4--6]{Edelman2009}. Our investigation is speculative
and exploratory. None of the three routes below gives the full calculus.

There is an obstruction even for formal moments. Let $\mathrm{W}_n$
be the Gram matrix of $n$ independent standard Gaussian vectors in
$\mathbb R^d$. For a polynomial $p$ in its entries, let $L_{\beta,n}(p)$
be the value at $d=\beta$ of the polynomial $d\mapsto\mathbb E p(\mathrm{W}_n)$.
For every positive noninteger $\beta$, Proposition~\ref{prop:gram} gives
\[
  L_{\beta,n}\bigl((\det\mathrm{W}_n)^2\bigr)
  =\prod_{j=0}^{n-1}(\beta-j)(\beta-j+2)<0,
  \qquad n=\lfloor\beta\rfloor+2 .
\]
For $\beta=3/2$ and $n=3$ this gives $-315/64$. Polarization expresses
the determinant as a polynomial in the six squared lengths above.
No joint law can therefore preserve all their continued Gaussian moments.

\subsection{Three routes}

The cone has Hausdorff dimension $\beta$. The squared distance to the
terminal line is a squared Bessel bridge of dimension $\beta-1$.
On a network, the loop intensity is $\beta/2$.

\smallskip
\noindent\textit{Fractal cones (Section~\ref{sec:cones}).}
Can $\beta$ be the Hausdorff dimension of the support of a single
ghost? For every $\beta>1$ we construct a closed Euclidean cone $F$
such that $\mu=\mathrm{H}^\beta\!\restriction_F$ has support $F$ and
\[
  \mu(\overline B(0,r))=Cr^\beta,\qquad r>0,\quad 0<C<\infty .
\]
This volume identity is necessary and sufficient for Gaussian weighting
by $\mathrm{e}^{-|x|^2/(2t)}$ to give \eqref{eq:chi-density} after
normalization. A line suffices at $\beta=1$. A set of Hausdorff dimension
below one has a null image under the Lipschitz distance map.

The cone supplies no product of ghosts. For independent copies,
$X_1+X_2\overset{\mathrm{d}}{=}\sqrt2\,X$ would force $X$ to be Gaussian
and its support to be a linear subspace, excluding noninteger $\beta$.
For $k\geq1$, a suitable cone law admits a projection with law
$N(0,tI_k)$ precisely when $\beta=k$ or $\beta\geq k+1$
(Theorem~\ref{thm:coordinates}).

\smallskip
\noindent\textit{Bessel bridges (Section~\ref{sec:bridges}).}
For standard Brownian motion $B$ in $\mathbb R^d$, the two increments
$B_s$ and $B_T-B_s$ are independent at each fixed $0<s<T$ and have
the same sum $B_T$ at every split. Can we preserve their lengths and
inner product jointly over all splits? For $\beta\geq1$ take independent
$R\sim\gamma_{\beta,T}$, a real Brownian bridge $b$ from zero to zero
on $[0,T]$, and a squared Bessel bridge $U$ of dimension $\beta-1$
with the same endpoints and duration. Set $U=0$ at $\beta=1$. Then
\[
  D_s=\left(\frac{s}{T}R+b_s,\sqrt{U_s}\right),\qquad 0\leq s\leq T,
\]
gives the required law with $D$ in place of $B$ in the sense of
Theorem~\ref{thm:bridge-forms}. Below dimension one the mean Gram
determinant of the increments would be $\beta(\beta-1)s(T-s)<0$.
The construction gives inner products with $D_T$ and leaves out
those between two distinct interior positions.

\smallskip
\noindent\textit{Markov loop soups (Section~\ref{sec:loops}).}
On a finite network with killing and Green matrix $G$, let $L_x$ be
the total time spent at $x$ by a Poisson soup of loops of intensity
$\beta/2$. For every $\beta>0$, the field $Q_x=2L_x$ satisfies
\[
  \mathbb E\exp\left(-\sum_x\lambda_xQ_x\right)
   =\det(I+2G\Lambda)^{-\beta/2},
   \qquad \Lambda=\operatorname{diag}(\lambda_x)\geq0 .
\]
For integer $\beta$ this is the law of the sum of squares of $\beta$
independent Gaussian free fields. The transform only tests diagonal
matrices $\Lambda$. It specifies the joint law of the lengths and
leaves the angles undetermined. To retain inner products with $k$ fixed vectors
when $\beta>k$, we use Gaussian regression and an independent soup of
intensity $(\beta-k)/2$ killed at the fixed sites. Twice its occupation
field gives the squared distance to their span. On an interval the
corresponding Brownian loop occupation density is precisely the squared
Bessel bridge, with the normalization of Section~\ref{subsec:interval-loops}.

\subsection{Sharp bounds and the common obstruction}

Fix $k\geq1$ distinct sites $p_1,\ldots,p_k$. For a vector field $D$ we
retain $|D_x|^2$ and
$\langle D_x,D_{p_j}\rangle$ for every $x$ and $j$, including the
Gram matrix at the fixed sites. The required Gaussian transform
\eqref{eq:fixed-transform} tests one variable site per squared norm.
For Brownian motion with distinct positive observation times, the
exact condition for a continuous realization is
\[
  \beta\in\{1,2,\ldots\}\qquad\text{or}\qquad \beta\geq k .
\]
The same criterion holds on a finite network with killing if at least
one site remains free, and on the Sierpi\'nski gasket with zero boundary
values and fixed sites off the boundary. Theorem~\ref{thm:regression}
gives the common argument. See Corollaries~\ref{cor:times} and~\ref{cor:network}
and Theorem~\ref{thm:gasket}.

Why does one more fixed vector matter? The $k$ fixed vectors and
one additional vector already give a full Gram matrix. For noninteger
$\beta>1$, put $m=\lfloor\beta\rfloor$. We obtain three sharp bounds.
\[
\begin{array}{lc}
  \text{Quantity} & \text{Maximum}\\ \hline
  \text{Rank of a centered Gaussian linear image of a cone law}
     & m-1\\
  \text{Fixed Brownian positions tested against all positions}
     & m\\
  \text{Vectors in a full Gram matrix for nonsingular covariance}
     & m+1
\end{array}
\]
The last bound follows from the Wishart criterion of \citet{Gindikin1975}
in Theorem~\ref{thm:wishart}. To see the obstruction, first take integer
dimension. Congruence by the inverse square root of the covariance
matrix gives the Gram law of independent standard Gaussian vectors.
The same change of variables applies to the continued moments. At
size $m+2$ we thus recover the negative expectation of a square from
Section~\ref{subsec:edelman}. The obstruction uses mixed moments that
the rules for independent pairs leave unspecified.
\emph{On which subalgebras of Gaussian observables does polynomial
continuation in dimension preserve positivity?}

\section{Fractal cones and Gaussian coordinates}
\label{sec:cones}

We begin with the volume scaling suggested by
\citet[Section~6]{Edelman2009}. For $\beta=3/2$ consider the rays
through a regular Cantor set of dimension $1/2$ on the unit circle.
The first question is whether Gaussian weighting of Hausdorff
measure on the union of these rays gives exactly the desired length
law. We then ask which coordinates and inner products can accompany
this length.

We use $\operatorname{Gamma}(a,\theta)$ with shape $a>0$ and scale
$\theta>0$, of density $x^{a-1}\mathrm{e}^{-x/\theta}/(\Gamma(a)\theta^a)$
for $x>0$. We set $\gamma_{\beta,0}=\delta_0$. For $t>0$ and
$R\sim\gamma_{\beta,t}$, we have
\begin{equation}
\label{eq:gamma-square}
  R\overset{\mathrm{d}}{=}\sqrt{t}\,\chi_\beta,
  \qquad R^2\sim\operatorname{Gamma}(\beta/2,2t).
\end{equation}
In particular $\mathbb E R^2=\beta t$, and more generally
\begin{equation}
\label{eq:radial-moments}
  \mathbb E R^p
  =(2t)^{p/2}\frac{\Gamma((\beta+p)/2)}{\Gamma(\beta/2)},
  \qquad p>-\beta.
\end{equation}
We use $\mathrm{H}^s$ for Hausdorff measure with any fixed standard
normalization. This choice affects the volume constant $C$ and cancels
in the probability measure. All restrictions are to Borel sets.

\subsection{The exact radial volume criterion}
\label{sec:radial}
\label{prop:radial}
\noindent\textbf{Proposition.}
Let $(F,d)$ be a metric space with a distinguished point $o$, and let $\mu$
be a Borel measure. Write $\rho(x)=d(o,x)$. Suppose that, for constants
$C\in(0,\infty)$ and $\beta>0$,
\begin{equation}
\label{eq:volume}
  \mu\{x:\rho(x)\leq r\}=Cr^\beta,
  \qquad r>0.
\end{equation}
Then, for every $t>0$,
\begin{equation}
\label{eq:weighted-gaussian}
  \nu_t(\mathrm{d}x)=\frac{1}{Z_t}\mathrm{e}^{-\rho(x)^2/(2t)}\,\mu(\mathrm{d}x),
  \qquad
  Z_t=C\beta\,2^{\beta/2-1}\Gamma(\beta/2)t^{\beta/2},
\end{equation}
is a probability measure, and
\begin{equation}
\label{eq:radial-shadow}
  \rho_{\#}\nu_t=\gamma_{\beta,t}.
\end{equation}
Conversely, if the Gaussian weighting of a Borel measure is defined with
$0<Z_t<\infty$ and satisfies \eqref{eq:radial-shadow} for one $t>0$, then
\eqref{eq:volume} holds for some $C\in(0,\infty)$.

\begin{proof}
The pushforward $\eta=\rho_{\#}\mu$ has distribution function
$\eta([0,r])=Cr^\beta$. Continuity from above at zero gives
$\eta(\{0\})=0$, and subtraction on intervals gives
\[
  \eta(\mathrm{d}r)=C\beta r^{\beta-1}\,\mathrm{d}r.
\]
Consequently,
\[
  Z_t=C\beta\int_0^\infty r^{\beta-1}\mathrm{e}^{-r^2/(2t)}\,\mathrm{d}r
  =C\beta\,2^{\beta/2-1}\Gamma(\beta/2)t^{\beta/2}.
\]
The same pushforward calculation gives \eqref{eq:radial-shadow}.
Conversely,
\[
  \rho_{\#}\nu_t(\mathrm{d}r)=Z_t^{-1}\mathrm{e}^{-r^2/(2t)}\eta(\mathrm{d}r).
\]
Since the weight is strictly positive, \eqref{eq:chi-density} implies
\[
  \eta(\mathrm{d}r)=
  \frac{Z_t}{2^{\beta/2-1}\Gamma(\beta/2)t^{\beta/2}}
  r^{\beta-1}\,\mathrm{d}r.
\]
Integrating from zero to $r$ proves the converse.
\end{proof}

Assume $0<Z_t<\infty$ and write $\eta=\rho_{\#}\mu$. The radius under
Gaussian weighting has measure
\begin{equation}
\label{eq:general-radius}
  Z_t^{-1}\mathrm{e}^{-r^2/(2t)}\eta(\mathrm{d}r).
\end{equation}
If $V(r)=\mu\{\rho\leq r\}$, then $\eta$ is the Lebesgue--Stieltjes
measure associated with $V$, including any mass at zero. Neither
$\dim_{\mathrm{H}}F=\beta$ nor two-sided bounds
$c_1r^\beta\leq V(r)\leq c_2r^\beta$ force the exact law
\eqref{eq:chi-density}. Proposition~\ref{prop:radial} identifies the exact
necessary and sufficient radial condition for this weighting procedure.

The weighted half-line
\begin{equation}
\label{eq:half-line}
  \bigl([0,\infty),|r-s|,r^{\beta-1}\,\mathrm{d}r\bigr)
\end{equation}
already satisfies that condition for every $\beta>0$. Its support, with
the displayed metric, has Hausdorff dimension one, regardless of $\beta$.
Thus a volume-growth exponent about a distinguished point need not be the
Hausdorff dimension of the support.

\subsection{A metric obstruction below dimension one}
\label{prop:metric-obstruction}
\noindent\textbf{Proposition.}
Let $(F,d)$ have Hausdorff dimension strictly smaller than one. For any
$o\in F$, the distance from $o$ of a random point of $F$ cannot have an
absolutely continuous probability distribution on $[0,\infty)$.

\begin{proof}
The map $\rho(x)=d(o,x)$ is $1$-Lipschitz, so
\[
  \dim_{\mathrm{H}}\rho(F)\leq\dim_{\mathrm{H}}F<1.
\]
Hence $\rho(F)$ is contained in a Borel subset of the real line having
Lebesgue measure zero. Every distance distribution is concentrated on
that null set and is therefore singular with respect to Lebesgue measure.
\end{proof}

In particular, for $0<\beta<1$ one cannot simultaneously require
$\dim_{\mathrm{H}}F=\beta$, interpret the ghost norm as distance in that
same metric, and obtain $\chi_\beta$. This does not exclude weighted
spaces such as \eqref{eq:half-line}, arbitrary measurable observables,
or other notions of effective dimension.

\subsection{Regular angular sets}
\label{lem:angular-sets}
\noindent\textbf{Lemma.}
For every $s>0$, there is a compact set $K$ in a Euclidean unit sphere
and a finite Borel measure $\sigma_0$ with support $K$ such that
\begin{equation}
\label{eq:ahlfors}
  c\varepsilon^s\leq
  \sigma_0\bigl(K\cap B(\theta,\varepsilon)\bigr)
  \leq C\varepsilon^s,
  \qquad \theta\in K,\quad 0<\varepsilon\leq\operatorname{diam}K,
\end{equation}
for some $0<c\leq C<\infty$. In particular,
$\dim_{\mathrm{H}}K=s$ and $0<\mathrm{H}^s(K)<\infty$.

\begin{proof}
First suppose $0<s<1$. Set $a=2^{-1/s}<1/2$, and form the compact Cantor
set in $[0,1]$ generated by $x\mapsto ax$ and $x\mapsto1-a+ax$.
Give each interval at level $j$ mass $2^{-j}=a^{js}$. Choose $j$ so that
$a^j<\varepsilon\leq a^{j-1}$. The level-$j$ interval containing a given
point is contained in the ball of radius $\varepsilon$ about that point.
Also, such a ball meets only a bounded number of level-$j$ intervals,
with a bound depending on $a$. Indeed, distinct level-$j$ intervals are separated
by at least $(1-2a)a^{j-1}$. These observations give \eqref{eq:ahlfors}.

For noninteger $s=k+u$, where $k\geq0$ is an integer and $0<u<1$, take the
product of $[0,1]^k$ with the preceding $u$-dimensional Cantor set,
equipped with the product measure. For integer $s\geq1$, use the cube
$[0,1]^s$. Product balls for the maximum metric give the required bounds.
The Euclidean metric is comparable to that metric. A bounded subset of
$\mathbb R^\ell$ embeds bi-Lipschitzly into the unit sphere in
$\mathbb R^{\ell+1}$ by
\[
  u\longmapsto\frac{(u,1)}{\sqrt{1+|u|^2}}.
\]
This preserves the two-sided estimates, up to constants.

For completeness, the measure bounds imply the Hausdorff-measure assertion
as follows. The upper bound on the measure of balls gives a positive lower
bound for the $s$-dimensional cost of any sufficiently fine cover of $K$.
For the reverse estimate, a maximal family of disjoint balls of radius
$\varepsilon/2$, centered in $K$, has at most a constant times
$\varepsilon^{-s}$ members by the lower measure bound. The corresponding
balls of radius $\varepsilon$ cover $K$, giving a uniform upper bound on
its $s$-dimensional covering cost. Hence $0<\mathrm{H}^s(K)<\infty$,
which also gives its Hausdorff dimension.
\end{proof}

\subsection{Exact radial volume growth on a cone}
\label{thm:cone}
\noindent\textbf{Theorem.}
Fix $\beta>1$, and choose a compact $(\beta-1)$-regular angular set
$K\subset\mathbb S^{m-1}$ as in Lemma~\ref{lem:angular-sets}. Define
\begin{equation}
\label{eq:cone}
  F=\{r\theta:r\geq0,\ \theta\in K\}\subset\mathbb R^m,
  \qquad \mu=\mathrm{H}^\beta\!\restriction_F.
\end{equation}
Then $F$ is closed, $\dim_{\mathrm{H}}F=\beta$, and $\mu$ is locally
finite with support $F$. There is a constant $C\in(0,\infty)$ such that
\begin{equation}
\label{eq:cone-volume}
  \mathrm{H}^\beta(F\cap\overline B(0,r))=Cr^\beta,
  \qquad r>0.
\end{equation}
Consequently the probability measure
\begin{equation}
\label{eq:cone-gaussian}
  \nu_t(\mathrm{d}x)=\frac{1}{Z_t}\mathrm{e}^{-|x|^2/(2t)}
  \mathrm{H}^\beta\!\restriction_F(\mathrm{d}x)
\end{equation}
satisfies $|X|\sim\gamma_{\beta,t}$ when $X\sim\nu_t$.

\begin{proof}
To see that $F$ is closed, observe that a convergent sequence of
nonzero cone points has convergent radii, and, if the limiting radius is
positive, its normalized directions converge in $K$.

On every annulus with $0<a\leq r\leq b<\infty$, the polar map is
bi-Lipschitz. Indeed, for unit vectors $\theta,\varphi$,
\begin{equation}
\label{eq:polar-distance}
  |r\theta-u\varphi|^2
  =(r-u)^2+ru|\theta-\varphi|^2.
\end{equation}
Since $a^2\leq ru\leq b^2$, this is comparable to the squared product
metric on $[a,b]\times K$. The product of Lebesgue measure on $[a,b]$
and the regular angular measure has two-sided ball bounds of exponent
$1+(\beta-1)=\beta$. The covering argument in
Lemma~\ref{lem:angular-sets} therefore shows that each nondegenerate
closed annular piece of $F$ has positive finite $\mathrm{H}^\beta$
measure, and has Hausdorff dimension $\beta$.

Let $A=F\cap\{1/2\leq|x|\leq1\}$. The sets $2^{-j}A$, $j\geq0$,
cover $F\cap\overline B(0,1)$ except for the origin. Hausdorff measure
scales under similarities, so
\[
  0<\mathrm{H}^\beta(A)
  \leq\mathrm{H}^\beta(F\cap\overline B(0,1))
  \leq\mathrm{H}^\beta(A)\sum_{j=0}^\infty2^{-j\beta}<\infty.
\]
The origin has zero $\mathrm{H}^\beta$ measure. Thus the middle quantity
is an admissible constant $C$.

Since $rF=F$ and $\mathrm{H}^\beta(rE)=r^\beta\mathrm{H}^\beta(E)$,
\eqref{eq:cone-volume} follows. This proves local finiteness. The
annular regularity gives positive measure to every relative neighborhood
of every nonzero cone point, and \eqref{eq:cone-volume} gives the same
conclusion at zero. Thus $\mu$ has support $F$.

Finally, $F$ is a countable union of annular pieces and the origin, so
its Hausdorff dimension is exactly $\beta$. Applying
Proposition~\ref{prop:radial} proves the assertion about \eqref{eq:cone-gaussian}.
\end{proof}

For $1<\beta<2$, the angular set can be a regular Cantor set embedded in
an arc of the circle, so the cone lies in the plane. For $\beta=1$, the
ordinary line with its one-dimensional Hausdorff measure gives the usual
one-dimensional Gaussian. Theorem~\ref{thm:cone} concerns positive measures
on actual Euclidean subsets, not a formal continuation of measures.

\subsection{A precise angular disintegration}
\label{prop:polar}

There is a probability measure $\sigma$ on $K$ such that
\begin{equation}
\label{eq:cone-polar}
  \int_F f(x)\,\mu(\mathrm{d}x)
  =C\beta\int_K\int_0^\infty
    f(r\theta)r^{\beta-1}\,\mathrm{d}r\,\sigma(\mathrm{d}\theta)
\end{equation}
for every nonnegative Borel function $f$. In particular, under
\eqref{eq:cone-gaussian}, the variables $|X|$ and $X/|X|$ are independent,
with respective laws $\gamma_{\beta,t}$ and $\sigma$.

To prove this, for a Borel set $E\subset K$ define
\[
  \sigma(E)=C^{-1}\mu\{x:0<|x|\leq1,\ x/|x|\in E\}.
\]
Homogeneity gives
\[
  \mu\{x:0<|x|\leq r,\ x/|x|\in E\}=Cr^\beta\sigma(E).
\]
Subtracting this identity at two radii proves \eqref{eq:cone-polar} on
polar rectangles. Equality of the resulting sigma-finite measures and
then integration prove the general formula.

This argument does not identify $\sigma$ with normalized
$\mathrm{H}^{\beta-1}\!\restriction_K$, nor is such an identification
needed. More importantly, it does not identify scalar products of
independent $\sigma$-distributed directions with any universal angular
law.

\subsection{How many Gaussian coordinates can a cone carry?}
\label{thm:coordinates}
\noindent\textbf{Theorem.}
Let $\beta>0$ and let $k\geq1$ be an integer. Consider closed cones
$F\subset\mathbb R^m$ of Hausdorff dimension $\beta$ with
$0<\mathrm{H}^{\beta}(F\cap\overline B(0,1))<\infty$, and let $X$
have law \eqref{eq:cone-gaussian} for $t>0$. There exist such a cone
and an orthogonal projection $P$ onto a $k$-dimensional subspace with
$PX\sim N(0,tI_k)$ if and only if
\begin{equation}
\label{eq:coordinate-range}
  \beta=k\qquad\text{or}\qquad \beta\geq k+1.
\end{equation}
We identify the range of $P$ isometrically with $\mathbb R^k$.
The same bound holds for every linear map $B:\mathbb R^m\to\mathbb R^k$
such that $BX\sim N(0,tI_k)$. In fact $|X|^2-|BX|^2$ is independent
of $BX$. It vanishes almost surely for $\beta=k$ and has law
$\operatorname{Gamma}((\beta-k)/2,2t)$ for $\beta>k$. In particular
$|X|^2-|PX|^2=|(I-P)X|^2$ gives the squared distance to the subspace.

\begin{proof}
A radial tilt changes the variance of every Gaussian coordinate by
the same factor. Indeed by homogeneity $\sqrt{s/t}\,X$ has law
$\nu_s$ for all $s>0$. Write $Y=BX$. For $\lambda\geq0$ put
$s=t/(1+2t\lambda)$. Since $Z_s/Z_t=(s/t)^{\beta/2}$ in
\eqref{eq:weighted-gaussian}, for every bounded nonnegative Borel
function $f$ on $\mathbb R^k$ we have
\begin{align*}
  \mathbb E\bigl[f(Y)\mathrm{e}^{-\lambda |X|^2}\bigr]
    &=(s/t)^{\beta/2}\int_{\mathbb R^k}
     f(y)\frac{\mathrm{e}^{-|y|^2/(2s)}}{(2\pi s)^{k/2}}\,\mathrm{d}y\\
    &=(1+2t\lambda)^{-(\beta-k)/2}
       \mathbb E\bigl[f(Y)\mathrm{e}^{-\lambda |Y|^2}\bigr].
\end{align*}
By truncation we can replace $f(y)$ by $f(y)\mathrm{e}^{\lambda|y|^2}$.
Taking $f=1$ shows that the transform of $|X|^2-|Y|^2$ grows at most
polynomially as $\lambda\to\infty$. Negative values with positive
probability would give at least exponential growth. The difference
is therefore nonnegative and its transform is at most one, forcing
$\beta\geq k$. Uniqueness of the Laplace transform for general $f$
gives the claimed law and independence.

For $\beta>k$ the locally Lipschitz map
$x\mapsto(Bx,|x|^2-|Bx|^2)$ carries the cone law to an absolutely
continuous probability measure on $\mathbb R^{k+1}$. On each bounded
ball this map is Lipschitz, so its image of $F$ has Hausdorff dimension
at most $\beta$ by countable stability. It follows that $\beta\geq k+1$.
For any centered Gaussian linear image of $X$, restrict to its support
and normalize the covariance to $tI_k$. Thus the bound applies with
$k$ equal to the rank of the covariance.

Conversely, use $\mathbb R^k$ for $\beta=k$. For $\delta=\beta-k\geq1$
take $D$ from Theorem~\ref{thm:cone} in dimension $\delta$, using the
line if $\delta=1$. Put $F=\mathbb R^k\times D$ and
$\mu=\mathrm{H}^{k+\delta}\!\restriction_F$. We only need the image
of $\mu$ by $(z,y)\mapsto(z,|y|)$. For $r>0$ set
\[
  \Lambda_r(E)=\mu\{(z,y):z\in E,\ r/2<|y|\leq r\},
  \qquad E\subset\mathbb R^k\ \text{Borel}.
\]
On a bounded cube times a nondegenerate closed annulus of $D$, the
product of Lebesgue measure and the regular measure used in the proof
of Theorem~\ref{thm:cone} has two-sided ball bounds of exponent
$k+\delta$. Thus $\Lambda_1$ is locally finite and nonzero. Translation
invariance gives $\Lambda_1=c\,\mathrm{d}z$ for some $c>0$, and dilation
gives $\Lambda_r(E)=r^{k+\delta}\Lambda_1(r^{-1}E)=cr^\delta|E|$.
The axis $\mathbb R^k\times\{0\}$ is null for $\mu$. Summing the dyadic
shells and differentiating in the radial variable gives
\begin{equation}
\label{eq:product-radial}
  \bigl((z,y)\mapsto(z,|y|)\bigr)_{\#}\mu
  =\frac{c\delta}{1-2^{-\delta}}\,
      \mathrm{d}z\,r^{\delta-1}\mathrm{d}r,\qquad r>0.
\end{equation}
In particular the unit ball has positive finite measure, so $F$ has
dimension $\beta$ by dilation and countable stability. Weighting by
$\mathrm{e}^{-(|z|^2+r^2)/(2t)}$ and normalizing gives the desired
product law.
\end{proof}

For $1<\beta<2$, no nonzero centered Gaussian variable can be obtained
by a linear map on such a cone. The Gaussian real part constructed in
Proposition~\ref{prop:splitting} will use additional randomness.

\subsection{The obstruction to Gaussian vector addition}
\label{sec:limitations}
\label{prop:vector-stability}

For cone-valued random variables $X$ and $Y$ which are almost surely
nonzero, Euclidean addition gives
\begin{equation}
\label{eq:cone-addition}
  |X+Y|^2=|X|^2+|Y|^2+
  2|X||Y|\left\langle\frac{X}{|X|},\frac{Y}{|Y|}\right\rangle.
\end{equation}
The last factor depends on the angular measure. The sum also need not
belong to the cone. For example, choose $K$ in a cap where
$\theta_1\geq c>0$. For $X,Y$ independent with law $\nu_1$,
\[
  \mathbb E|X+Y|^2=2\beta+2|\mathbb EX|^2>2\beta.
\]
Thus even its second radial moment differs from that of
$\sqrt2\,\chi_\beta$. Symmetrizing a cone removes this particular
nonzero-mean obstruction, but does not determine its angular laws.

There is a stronger obstruction to ordinary vector-valued Gaussian
stability. If an $\mathbb R^m$-valued random variable $X$ has finite
second moment and, for independent copies,
\begin{equation}
\label{eq:vector-stability}
  X_1+X_2\overset{\mathrm{d}}{=}\sqrt2\,X,
\end{equation}
then $X$ is a centered, possibly degenerate, Gaussian vector. Indeed,
expectations in \eqref{eq:vector-stability} force $\mathbb EX=0$.
Iteration shows that the normalized sum of $2^j$ independent copies
has the same law as $X$. The multivariate central limit theorem identifies
this law with $N(0,\operatorname{Cov}X)$.

The support of a Gaussian vector is an affine subspace, since the
vector is an affine image of a standard Gaussian. Therefore
a law with full support equal to a noninteger-dimensional cone cannot
satisfy \eqref{eq:vector-stability}. This is an obstruction to ordinary
vector addition, not to a convolution defined directly on radial laws.

\subsection{A positivity obstruction for continued Gram identities}
\label{prop:gram}

One can give up vector addition and ask only for the lengths and
inner products of several vectors. This weaker requirement already
tests the joint law of the pairwise sums in Section~\ref{sec:scope}.
We first treat the moments without assuming a geometric realization.

For an integer $d\geq1$, let $G$ be a $d\times k$ matrix of
independent $N(0,1)$ entries and put $\mathrm{W}_k=G^{\mathsf T}G$.
For every polynomial $p$ in the entries of a real symmetric matrix,
$\mathbb E p(\mathrm{W}_k)$ is a polynomial in $d$. Indeed, expand a
monomial using $(\mathrm{W}_k)_{ij}=\sum_{a=1}^d G_{ai}G_{aj}$.
The expected value of a term depends on the row indices only through
their pattern of equalities. Each pattern with $r$ distinct indices
occurs $d(d-1)\cdots(d-r+1)$ times. Evaluating the resulting polynomial
for $\mathbb E p(\mathrm{W}_k)$ at $d=\beta$ defines $L_{\beta,k}(p)$.

\noindent\textbf{Proposition.}
For every $\beta>0$ and integer $k\geq1$,
\begin{equation}
\label{eq:continued-gram}
  L_{\beta,k}(\det\mathrm{W}_k)=\prod_{j=0}^{k-1}(\beta-j),
  \qquad
  L_{\beta,k}\bigl((\det\mathrm{W}_k)^2\bigr)
    =\prod_{j=0}^{k-1}(\beta-j)(\beta-j+2).
\end{equation}
For noninteger $\beta$ and $k=\lfloor\beta\rfloor+2$, both products
are negative. In particular $L_{\beta,k}$ fails to be positive on
squares, even without requiring a positive semidefinite matrix model.

\begin{proof}
For integers $d\geq k$, apply Gram--Schmidt to the columns of $G$.
Let $S_j$ be the squared distance of column $j+1$ to the span of
the first $j$ columns, starting with the zero subspace. This span
has dimension $j$ almost surely. Conditional on the first $j$ columns,
the orthogonal projection of column $j+1$ onto the complement is
standard Gaussian there. Hence $S_j$ has law $\chi^2_{d-j}$ independent
of the preceding columns. The variables $S_0,\ldots,S_{k-1}$ are
therefore independent, and the triangular factorization gives
\begin{equation}
\label{eq:integer-gram}
  \det\mathrm{W}_k=\prod_{j=0}^{k-1}S_j,\qquad
  \mathbb E S_j=d-j,\qquad \mathbb E S_j^2=(d-j)(d-j+2).
\end{equation}
Taking the first two moments and using polynomial identity gives
\eqref{eq:continued-gram}. At the stated order only the last factor
$\beta-j$ is negative and every $\beta-j+2$ is positive.
\end{proof}

For $\beta=3/2$ and $k=3$ the continued mean determinant is $-3/8$.
This alone excludes a positive semidefinite Gram matrix. The continued
second moment $-315/64$ excludes any real random variable with those
moments. The distinction matters even if only lengths are observed.
Indeed the identity
\[
  2\langle x_i,x_j\rangle
   =|x_i+x_j|^2-|x_i|^2-|x_j|^2
\]
expresses the determinant as a polynomial in the squared lengths of
the vectors and their pairwise sums. Prescribing all mixed moments of
these lengths would force the same contradiction. Prescribing the law
of each sum separately leaves these mixed moments undetermined.

\subsection{The admissible sizes of Gaussian Gram matrices}
\label{thm:wishart}
\noindent\textbf{Theorem (Gindikin set for real Wishart laws).}
Let $m\geq1$ be an integer and $\beta>0$. There is a random real
symmetric positive semidefinite matrix $\mathrm{W}$ of order $m$ with
\begin{equation}
\label{eq:wishart-lt}
  \mathbb E\exp(-\operatorname{Tr}(A\mathrm{W}))
  =\det(I_m+2A)^{-\beta/2},\qquad A=A^{\mathsf T}\geq0,
\end{equation}
if and only if $\beta$ is a positive integer or $\beta\geq m-1$.
For any positive definite covariance matrix $C$ of order $m$, the
replacement of the right side by $\det(I_m+2CA)^{-\beta/2}$ gives
the same parameter set.

This is the real symmetric case of the positivity criterion of
\citet{Gindikin1975}. See also \citet[Theorem~G]{Mayerhofer2010},
with shape $\beta/2$ and scale $2C$. We give the proof to relate the
obstruction in Proposition~\ref{prop:gram} to the triangular
factorization of \citet{Bartlett1934}.

\begin{proof}
Applying the congruence by $C^{1/2}$ or its inverse reduces the
question to $C=I_m$.
For $\beta=d$ a positive integer, take $\mathrm{W}=G^{\mathsf T}G$
with $d$ independent standard Gaussian rows of length $m$. Integration
row by row gives \eqref{eq:wishart-lt}, including when $d<m$.

For necessity, the trace has law $\operatorname{Gamma}(m\beta/2,2)$
by testing $A=\lambda I_m$. Every entry is bounded in absolute value
by the trace. The transform is therefore analytic near zero, and its
Taylor coefficients are determined by its values on positive definite
matrices. Each joint moment of order $j$ is a polynomial in $\beta$
of degree at most $j$, by expanding
$\exp(-(\beta/2)\log\det(I_m+2A))$ at $A=0$. Hence the expected
determinant of any principal block of order $\ell\leq m$ is
$\prod_{i=0}^{\ell-1}(\beta-i)$ by \eqref{eq:continued-gram}.
If $\beta$ is nonintegral and $\beta<m-1$,
taking $\ell=\lfloor\beta\rfloor+2$ contradicts positivity.

For sufficiency when $\beta>m-1$, take a lower triangular matrix $L$
with independent entries on and below the diagonal,
\begin{equation}
\label{eq:bartlett}
  L_{ii}\sim\chi_{\beta-i+1},\qquad
  L_{ij}\sim N(0,1)\quad(j<i),\qquad \mathrm{W}=LL^{\mathsf T}.
\end{equation}
We argue by induction starting with \eqref{eq:gamma-square}. Write
\[
  L=\begin{pmatrix}r&0\\g&L_0\end{pmatrix},\qquad
  A=\begin{pmatrix}a&b^{\mathsf T}\\ b&D\end{pmatrix},
  \qquad M=I_{m-1}+2D .
\]
The lower block $L_0$ has parameter $\beta-1$ and contributes
$\det(M)^{-(\beta-1)/2}$. Integrating the first column with respect
to $g$ gives
\[
  \mathbb E_g\exp(-ar^2-2rb^{\mathsf T}g-g^{\mathsf T}Dg)
  =\det(M)^{-1/2}\exp\bigl(-r^2(a-2b^{\mathsf T}M^{-1}b)\bigr).
\]
The coefficient of $r^2$ inside the parentheses is nonnegative by
the Schur complement of $D+I_{m-1}/2$ in $A+\operatorname{diag}(0,I_{m-1}/2)$.
Integrating $r^2\sim\operatorname{Gamma}(\beta/2,2)$ and combining
the factors gives
\[
  \bigl[\det(M)(1+2a-4b^{\mathsf T}M^{-1}b)\bigr]^{-\beta/2}
  =\det(I_m+2A)^{-\beta/2}.
\]
This proves the claim. The endpoint $\beta=m-1>0$ was covered by
the integer construction.
\end{proof}

For $C=I_m$, diagonal tests give independent squared lengths with
law $\operatorname{Gamma}(\beta/2,2)$. Rank-one tests give
$v^{\mathsf T}\mathrm{W}v\overset{\mathrm{d}}{=}|v|^2\chi_\beta^2$
for every $v\in\mathbb R^m$. Thus for noninteger $\beta$ we can
sample the full Gram matrix of at most $\lfloor\beta\rfloor+1$ formal
independent Gaussian vectors. The rows of a square root give a
Euclidean realization of that matrix. Independence of those rows as
Euclidean vectors is a separate requirement.

For $\beta=3/2$ we can therefore realize the two lengths and the angle
of a single pair. We cannot keep the full Gaussian moment prescription
for three vectors. The next section keeps a common sum and varies its
decomposition into two increments.

\section{Bessel bridges and Brownian increments}
\label{sec:bridges}

Let $B$ be standard Brownian motion in $\mathbb R^d$ started at zero.
For each $0<s<T$ the increments $B_s$ and $B_T-B_s$ are independent.
The addition rule of Edelman gives the law of the length of their
sum at any one split. We want the joint law, as $s$ varies, of
\[
  \bigl(|B_s|^2,\ |B_T-B_s|^2,\ \langle B_s,B_T-B_s\rangle\bigr).
\]
The same terminal vector occurs at every split. We first identify the
angular law at one split, then use a squared Bessel bridge to couple
all the splits and extend the construction to several fixed times.

\subsection{The angular law and its parameter range}
\label{sec:angles}
\label{prop:angle}

For $\beta>1$, let $C_\beta$ have density
\begin{equation}
\label{eq:angle-density}
  q_\beta(c)=
  \frac{\Gamma(\beta/2)}{\sqrt\pi\,\Gamma((\beta-1)/2)}
  (1-c^2)^{(\beta-3)/2},\qquad -1<c<1.
\end{equation}
This is normalized by the beta integral, and
\begin{equation}
\label{eq:angle-beta}
  C_\beta^2\sim\operatorname{Beta}\left(\frac12,\frac{\beta-1}{2}\right).
\end{equation}
Its sign is a symmetric random sign independent of its square. If
$(a)_0=1$ and $(a)_j=a(a+1)\cdots(a+j-1)$ for $j\geq1$, then
\begin{equation}
\label{eq:angle-moments}
  \mathbb EC_\beta^{2j}=\frac{(1/2)_j}{(\beta/2)_j},
  \qquad \mathbb EC_\beta^{2j+1}=0.
\end{equation}
For $\beta=1$, define $C_1$ to be a symmetric sign. The same moment
formula holds.

At an integer $d\geq2$, $C_d$ is the first coordinate of a uniform point
on $\mathbb S^{d-1}$, and also the scalar product of two independent
uniform points on that sphere. One way to check the coordinate law is
to normalize $d$ independent standard Gaussians. The square of the first
coordinate is $U/(U+V)$, where $U$ and $V$ are independent gamma variables
with shapes $1/2$ and $(d-1)/2$ and common scale $2$.
Orthogonal invariance gives the scalar-product
interpretation. This is the angular variable used in the independent
addition and real-part prescriptions of \citet[Section~3]{Edelman2009}.

The density \eqref{eq:angle-density} is integrable only for $\beta>1$.
Moreover, its proposed moment continuation would give
$\mathbb EC_\beta^2=1/\beta>1$ for $0<\beta<1$, which is impossible
for a random variable in $[-1,1]$. Thus the full parameter range of the
radial law must not be transferred without qualification to this
angular law.

\subsection{A Gaussian coordinate and an independent residual radius}
\label{prop:splitting}
\noindent\textbf{Proposition.}
For $\beta>1$ and $t>0$, let $R\sim\gamma_{\beta,t}$ and let $C_\beta$
be independent of $R$. Then
\begin{equation}
\label{eq:splitting}
  Z=RC_\beta\sim N(0,t),\qquad
  \mathrm{W}=R\sqrt{1-C_\beta^2}\sim\gamma_{\beta-1,t},
\end{equation}
and $Z$ and $\mathrm{W}$ are independent. At $\beta=1$ the same statement holds
with $\mathrm{W}=0$ almost surely.

\begin{proof}
The beta--gamma splitting identity says that, if
$S\sim\operatorname{Gamma}(a+b,\theta)$ and
$U\sim\operatorname{Beta}(a,b)$ are independent, then $SU$ and
$S(1-U)$ are independent gamma variables of respective shapes $a,b$
and common scale $\theta$. Indeed, changing variables from $(S,U)$
to $(v,w)=(SU,S(1-U))$ has inverse Jacobian $1/(v+w)$ and gives the
joint density
\[
  \frac{v^{a-1}\mathrm{e}^{-v/\theta}}{\Gamma(a)\theta^a}
  \frac{w^{b-1}\mathrm{e}^{-w/\theta}}{\Gamma(b)\theta^b}.
\]
Apply this with $S=R^2$, $U=C_\beta^2$, $a=1/2$,
$b=(\beta-1)/2$, and $\theta=2t$. The independent symmetric sign
of $C_\beta$ then turns $\sqrt{SU}$ into an $N(0,t)$ variable.
The case $\beta=1$ follows by independently signing a half-normal
variable.
\end{proof}

This gives an actual coupling of a norm shadow and a Gaussian real-part
shadow, without a fractal. The residual radius is not an assertion that
there are $\beta-1$ sampled real coordinates. Below dimension one, even
this pair of shadows is impossible under the natural domination condition.
Indeed, if $R\sim\chi_\beta$, $Z\sim N(0,1)$, and $|Z|\leq R$ almost surely,
then
\begin{equation}
\label{eq:real-part-obstruction}
  1=\mathbb EZ^2\leq\mathbb ER^2=\beta.
\end{equation}
No independence hypothesis is needed for this obstruction.

\subsection{Radial addition by Bessel--Kingman convolution}
\label{sec:hypergroup}
\label{thm:convolution}

The Bessel--Kingman convolution gives the norm law of the sum of
independent isotropic Euclidean vectors \citep{Kingman1963,Roesler2007}.
To extend associativity to noninteger dimensions we use a rational
identity for each even moment.

\noindent\textbf{Theorem.}
For $\beta\geq1$ and $r,s\geq0$, set
\begin{equation}
\label{eq:convolution}
  \delta_r *_\beta\delta_s
  =\operatorname{Law}\left(\sqrt{r^2+s^2+2rsC_\beta}\right).
\end{equation}
Extend this operation to Borel probability measures by
\begin{equation}
\label{eq:convolution-mixtures}
  (\mu *_\beta\nu)(A)
  =\int_0^\infty\int_0^\infty
    (\delta_r *_\beta\delta_s)(A)\,\mu(\mathrm{d}r)\nu(\mathrm{d}s).
\end{equation}
It is a commutative, associative, probability-preserving convolution,
with identity $\delta_0$. Its point-mass kernel is weakly continuous
in $(r,s)$. At $\beta=1$,
\begin{equation}
\label{eq:dimension-one-convolution}
  \delta_r *_1\delta_s
  =\tfrac12\delta_{r+s}+\tfrac12\delta_{|r-s|}.
\end{equation}

\begin{proof}
Nonnegativity under the square root follows from $|C_\beta|\leq1$.
Commutativity, preservation of total mass, and the identity property
are immediate. Weak continuity of the point-mass kernel follows by
bounded convergence against bounded continuous test functions.
For $\beta=1$, convolution is transported from ordinary convolution
of symmetric measures on $\mathbb R$ by absolute value, so it is
associative.

Suppose $\beta>1$. For a nonnegative integer $m$, write
\begin{equation}
\label{eq:moment-polynomial}
  P_m^{(\beta)}(u,v)
  =\sum_{j=0}^{\lfloor m/2\rfloor}
    \binom m{2j}(u+v)^{m-2j}(4uv)^j
    \frac{(1/2)_j}{(\beta/2)_j}.
\end{equation}
Expanding the $m$th power and using \eqref{eq:angle-moments} gives
\[
  \int z^{2m}\,(\delta_r *_\beta\delta_s)(\mathrm{d}z)
  =P_m^{(\beta)}(r^2,s^2).
\]
For fixed $u,v$, this expression is rational in $\beta$, with no poles
on $(0,\infty)$. For fixed $\beta$, it is a polynomial in $u,v$.

Fix $r,s,t\geq0$. To compute the $2m$th moment of
$(\delta_r *_\beta\delta_s)*_\beta\delta_t$, integrate
$P_m^{(\beta)}(v,t^2)$ against the law of the squared intermediate
radius $v$. Each moment of $v$ is again given by
\eqref{eq:moment-polynomial}. Thus this iterated moment, and likewise
the moment from the other association, is rational in $\beta$.
For every integer $\beta=d\geq2$, both convolutions are norm laws
of sums of independent isotropic vectors in $\mathbb R^d$. Their
associativity follows from ordinary vector addition. Hence the difference
of the two rational moment expressions vanishes at infinitely many
integers. Its numerator is a polynomial and must vanish identically.
The two iterated convolutions therefore have equal even moments for
every $\beta>1$.

Both measures are supported on $[0,r+s+t]$. Polynomials in the squared
radius are dense in the continuous functions on that interval. Apply
polynomial approximation to $u\mapsto f(\sqrt u)$ on
$[0,(r+s+t)^2]$. Equality of the even moments therefore gives equality
of the measures. This proves associativity for three point masses.
Integration against arbitrary input probability measures, using the theorem
of Tonelli, proves the general assertion without moment assumptions on
the inputs.
\end{proof}

For $\beta>1$ and $r,s>0$, the support of
\eqref{eq:convolution} is $[|r-s|,r+s]$. In the standard hypergroup
terminology the involution is the identity and a Haar measure is,
up to a positive constant, $r^{\beta-1}\,\mathrm{d}r$
\citep[Section~1]{Roesler2007}. These statements concern measures on
an ordinary half-line.

\subsection{The Gaussian convolution semigroup}
\label{thm:gaussian-convolution}
\noindent\textbf{Theorem.}
For every $\beta\geq1$ and $s,t\geq0$,
\begin{equation}
\label{eq:gaussian-semigroup}
  \gamma_{\beta,s} *_\beta\gamma_{\beta,t}
  =\gamma_{\beta,s+t}.
\end{equation}

\begin{proof}
The case of a zero parameter follows from the identity element.
For $s,t>0$, choose independent
$R\sim\gamma_{\beta,s}$, $S\sim\gamma_{\beta,t}$, and $C_\beta$.
By Proposition~\ref{prop:splitting},
\[
  Z=SC_\beta\sim N(0,t),\qquad
  \mathrm{W}=S\sqrt{1-C_\beta^2}
\]
are independent of each other and of $R$. For $\beta>1$ we have
$\mathrm{W}\sim\gamma_{\beta-1,t}$, and for $\beta=1$ we have $\mathrm{W}=0$.
The squared radius in \eqref{eq:convolution} is
\[
  Q=(R+Z)^2+\mathrm{W}^2.
\]
For $\lambda\geq0$, a one-dimensional Gaussian integral gives
\[
  \mathbb E[\mathrm{e}^{-\lambda(R+Z)^2}\mid R]
  =(1+2t\lambda)^{-1/2}
   \exp\left(-\frac{\lambda R^2}{1+2t\lambda}\right).
\]
Combining this with the gamma Laplace transforms yields
\[
  \mathbb E\mathrm{e}^{-\lambda Q}
  =(1+2t\lambda)^{-\beta/2}
    \left(1+\frac{2s\lambda}{1+2t\lambda}\right)^{-\beta/2}
  =(1+2(s+t)\lambda)^{-\beta/2}.
\]
This identifies $Q$ as
$\operatorname{Gamma}(\beta/2,2(s+t))$, proving the theorem.
\end{proof}

This is Gaussian addition of variances at the level of radial laws.
Associativity of \eqref{eq:convolution-mixtures} does not supply a
single deterministic addition operation on sampled ghosts. A stochastic
kernel can be sampled, and iterated kernels define consistent radial
Markov chains. They leave the joint law of the Euclidean inner products
unspecified. There is also an elementary
multiplicative convolution, obtained by taking the law of $RS$ for
independent radii. Possessing both such operations on laws does not
by itself establish distributivity, conjugation, or matrix factorization
in a scalar algebra.

\subsection{Squared Bessel processes in positive dimension}
\label{sec:bessel}

The radial process exists on a larger parameter range than the preceding
angular convolution. For every $\beta>0$ and $q\geq0$, the stochastic
differential equation
\begin{equation}
\label{eq:besq}
  \mathrm{d}Q_t=2\sqrt{Q_t}\,\mathrm{d}B_t+\beta\,\mathrm{d}t,\qquad Q_0=q,
\end{equation}
has a unique nonnegative strong solution, the squared Bessel process
of dimension $\beta$. See \citet[Section~1]{PitmanWinkel2018}.
Its Laplace transform is
\begin{equation}
\label{eq:besq-laplace}
  \mathbb E_q\mathrm{e}^{-\lambda Q_t}
  =(1+2t\lambda)^{-\beta/2}
   \exp\left(-\frac{q\lambda}{1+2t\lambda}\right),
  \qquad \lambda\geq0.
\end{equation}
To verify this formula, fix a terminal time $T$ and substitute
\[
  u(s,x)=(1+2\lambda(T-s))^{-\beta/2}
   \exp\left(-\frac{\lambda x}{1+2\lambda(T-s)}\right)
\]
into $\partial_su+2x\partial_{xx}u+\beta\partial_xu=0$.
The formula of It\^o makes $u(s,Q_s)$ a bounded local martingale and hence
a martingale. Evaluation at $s=0,T$ gives \eqref{eq:besq-laplace}.
In particular, for $t>0$,
\begin{equation}
\label{eq:besq-from-zero}
  Q_0=0\quad\Longrightarrow\quad
  Q_t\sim\operatorname{Gamma}(\beta/2,2t),
  \qquad \sqrt{Q_t}\sim\gamma_{\beta,t}.
\end{equation}

Away from zero, the generator of $R_t=\sqrt{Q_t}$ is
\begin{equation}
\label{eq:bessel-generator}
  L_\beta f(r)
  =\frac12f''(r)+\frac{\beta-1}{2r}f'(r)
  =\frac{1}{2r^{\beta-1}}\frac{\mathrm{d}}{\mathrm{d}r}
       \left(r^{\beta-1}f'(r)\right).
\end{equation}
The expression on $(0,\infty)$ alone does not specify boundary behavior
at zero. Construction \eqref{eq:besq} fixes the process intended here.
In particular, we do not assert an unqualified global singular-drift
SDE for $R$ when $0<\beta<1$.

For $\beta\geq1$, the transition kernels of the Bessel process can also
be obtained from $\delta_r *_\beta\gamma_{\beta,t}$. See
\citet[Section~5]{Matysiak2016}. Indeed, the Gaussian integration used
above, with $R=r$ deterministic, gives exactly the Laplace transform
\eqref{eq:besq-laplace} with $q=r^2$. For $0<\beta<1$,
\eqref{eq:besq} still defines the process, even though the angular
probability law \eqref{eq:angle-density} is unavailable.

\subsection{The Pitman--Yor representation of the bridge}
\label{subsec:pinned}

Fix $T>0$. In integer dimension $d$, consider the random quadratic forms
\[
  (u,v)\longmapsto |uB_s+v(B_T-B_s)|^2,\qquad 0\leq s\leq T,
\]
where $B$ is standard Brownian motion in $\mathbb R^d$ starting at zero.
At $(1,1)$ every form takes the same value $|B_T|^2$. Conditional on
$B_T$, choose orthonormal axes with first vector $B_T/|B_T|$. The process
$B_s-(s/T)B_T$ is independent of $B_T$ and rotationally invariant,
so in these axes its coordinates are independent real Brownian bridges.
The first coordinate records the longitudinal fluctuation. Only the sum
of squares of the remaining $d-1$ coordinates enters the forms.

Write $Q^{(\delta)}$ for a squared Bessel process of dimension $\delta>0$
started at zero, and $U^{(\delta)}$ for its bridge from zero to zero
over $[0,T]$. We use the continuous version of the bridge obtained by
the Pitman--Yor time change \citep[Section~5, (5.a)]{PitmanYor1982},
scaled to duration $T$,
\begin{equation}
\label{eq:pinned-besq}
  U_s^{(\delta)}
  = (1-s/T)^2 Q^{(\delta)}_{s/(1-s/T)},\qquad 0\leq s<T,
  \qquad U_T^{(\delta)}=0.
\end{equation}
Set $Q^{(0)}=U^{(0)}=0$. Each family is additive in dimension under
pointwise addition of independent paths. For $Q$ this is the
Shiga--Watanabe property \citep{ShigaWatanabe1973}. Indeed, multiplying
the conditional transforms \eqref{eq:besq-laplace} for two independent
processes adds their dimensions and their current values. The conditional
law of the next sum thus depends only on the current sum. The time
change transfers this property to the bridges
\citep[Section~5, (5.d)]{PitmanYor1982}.

In dimension one, $Q^{(1)}$ has the law of $\mathrm{W}^2$ for a standard real
Brownian motion $\mathrm{W}$, by \eqref{eq:besq-laplace}. Thus $U^{(1)}$ has the
law of $b^2$ for a real Brownian bridge $b$ with covariance
\[
  k(s,t)=\min(s,t)-st/T,
\]
as one sees by applying the time change to $\mathrm{W}$. For $s_i\in[0,T]$
and $a_i\in\mathbb R$, $1\leq i\leq n$, it follows that
\begin{equation}
\label{eq:bridge-det}
  \mathbb E\exp\left(-\sum_i a_i^2 U^{(\delta)}_{s_i}\right)
  =\det(I_n+2K_0)^{-\delta/2},
  \qquad (K_0)_{ij}=a_i a_j k(s_i,s_j).
\end{equation}
Indeed, the negative logarithm of the left side is nonnegative and
additive in $\delta$, hence nondecreasing and linear. Its value at one
follows by Gaussian integration. The same proof gives the formula for
$Q^{(\delta)}$ with $k(s,t)$ replaced by $\min(s,t)$.

\subsection{A simultaneous construction for all splits}
\label{thm:bridge-forms}
\noindent\textbf{Theorem.}
Let $\beta>0$. There exists a continuous process of positive semidefinite
quadratic forms $\mathrm{H}_s$ on $\mathbb R^2$ satisfying
\begin{equation}
\label{eq:split-det}
  \mathbb E\exp\left(-\sum_{i=1}^n \mathrm{H}_{s_i}(u_i,v_i)\right)
  =\det(I_n+2K)^{-\beta/2}
\end{equation}
for every finite list of times $s_i\in[0,T]$ and real coefficients
$u_i,v_i$, where $K$ is the covariance matrix of
\[
  \bigl(u_i \mathrm{W}_{s_i}+v_i(\mathrm{W}_T-\mathrm{W}_{s_i})\bigr)_{1\leq i\leq n},
\]
if and only if $\beta\geq1$. For this range take independent
$R\sim\gamma_{\beta,T}$, $b$ and $U^{(\beta-1)}$ as above. Then a
realization is
\begin{equation}
\label{eq:split-forms}
  Z_s=b_s+\frac{s}{T}R,\qquad
  \mathrm{H}_s(u,v)=\bigl(uZ_s+v(R-Z_s)\bigr)^2
                    +(u-v)^2 U_s^{(\beta-1)}.
\end{equation}

Repeated times are allowed in \eqref{eq:split-det}. Scaling each pair
of coefficients by $\sqrt{\lambda_i}$ supplies arbitrary Laplace
parameters $\lambda_i\geq0$. The three evaluations at $(1,0),(0,1)$
and $(1,1)$ determine a quadratic form, so the formula specifies the
joint law. For integer $\beta=d$ it is exactly the transform obtained
by multiplying the contributions of $d$ independent Brownian coordinates.

\begin{proof}
For $\beta\geq1$, the forms in \eqref{eq:split-forms} are continuous
and positive semidefinite. Put
\[
  a_i=u_i-v_i,\qquad h_i=v_i+a_i s_i/T,\qquad A=I_n+2K_0,
\]
with $K_0$ as in \eqref{eq:bridge-det}. Brownian regression on $\mathrm{W}_T$
gives $K=K_0+T hh^{\mathsf T}$. Conditional on $R=r$, the first
squares in \eqref{eq:split-forms} come from a Gaussian vector of mean
$rh$ and covariance $K_0$. Completing the square and using independence
of the residual bridge gives the conditional transform
\[
  \det(A)^{-1/2}\exp(-r^2 h^{\mathsf T}A^{-1}h)
  \det(A)^{-(\beta-1)/2}.
\]
Integrating over $R^2\sim\operatorname{Gamma}(\beta/2,2T)$ gives
\[
  \bigl[\det(A)(1+2T h^{\mathsf T}A^{-1}h)\bigr]^{-\beta/2}
  =\det(I_n+2K)^{-\beta/2}
\]
by the matrix determinant lemma.

Conversely, fix $0<s<T$, put $t=T-s$, and write
$\mathrm{H}_s(u,v)=u^2 X_s+2uvP_s+v^2Y_s$. By \eqref{eq:split-det},
$X_s,Y_s$ are independent with respective laws
$\operatorname{Gamma}(\beta/2,2s)$ and $\operatorname{Gamma}(\beta/2,2t)$.
Both $\mathrm{H}_s(1,1)$ and $\mathrm{H}_s(1,-1)$ have law
$\operatorname{Gamma}(\beta/2,2T)$. Averaging their second moments gives
\[
  4\mathbb E P_s^2=\beta(\beta+2)T^2-\mathbb E(X_s+Y_s)^2
  =4\beta st.
\]
Thus positive semidefiniteness requires
\begin{equation}
\label{eq:split-obstruction}
  0\leq\mathbb E(X_sY_s-P_s^2)=\beta(\beta-1)st.
\end{equation}
This already forces $\beta\geq1$ at a single split.
\end{proof}

In fact, all these forms can be read from one continuous planar path
\[
  D_s=\left(Z_s,\sqrt{U_s^{(\beta-1)}}\right),\qquad
  D_0=(0,0),\qquad D_T=(R,0).
\]
Indeed $\mathrm{H}_s(u,v)=|uD_s+v(D_T-D_s)|^2$. Writing $X_s,Y_s,P_s$ for
the coefficients as in the proof, we have $\mathrm{H}_s(1,1)=R^2$ and
\begin{equation}
\label{eq:bridge-gram}
  X_s+P_s=RZ_s,\qquad X_sY_s-P_s^2=R^2 U_s^{(\beta-1)}.
\end{equation}
Thus the squared area of the parallelogram of the two increments,
divided by the squared terminal length, is itself a squared Bessel
bridge independent of that length. For $\beta=1$ the area vanishes
identically.

For $\beta=4$ the height of this path has a simple description in
terms of a running maximum. Let $L$ be a standard Brownian motion
independent of $(R,b)$, $M_t=\max_{0\leq r\leq t}L_r$ and
$\tau_s=s/(1-s/T)$. The $2M-L$ theorem of \citet{Pitman1975}
identifies $2M-L$ as a three-dimensional Bessel process started at
zero. By \eqref{eq:pinned-besq} we can therefore take
\[
  \sqrt{U_s^{(3)}}=(1-s/T)(2M_{\tau_s}-L_{\tau_s}),\qquad 0\leq s<T.
\]

\subsection{The angle at a fixed split}
\label{prop:bridge-angle}
\noindent\textbf{Proposition.}
Let $\beta\geq1$ and fix $0<s<T$. Write $X_r=\mathrm{H}_r(1,0)$,
$Y_r=\mathrm{H}_r(0,1)$ and $2P_r=R^2-X_r-Y_r$. The two paths
\[
  (X_r)_{0\leq r\leq s},\qquad (Y_{T-r})_{0\leq r\leq T-s}
\]
are independent squared Bessel processes of dimension $\beta$ started
at zero. The cosine $P_s/\sqrt{X_sY_s}$ has the law of $C_\beta$ and
is independent of the pair of paths.

\begin{proof}
In \eqref{eq:split-det} the corresponding scalar Brownian paths are
$\mathrm{W}_r$ up to $s$ and $\mathrm{W}_T-\mathrm{W}_{T-r}$ up to $T-s$. They are independent
Brownian motions on their respective intervals. The covariance matrix
is block diagonal, so the first assertion follows from the unpinned
version of \eqref{eq:bridge-det}.

Let $F$ be any finite nonnegative linear combination of evaluations
of these two squared radial paths. Write $F_1$ for the same combination
of the squares of the two scalar Brownian paths. Under the probability
measure with density $\mathrm{e}^{-F_1}/\mathbb E \mathrm{e}^{-F_1}$, the two scalar
endpoints $\mathrm{W}_s,\mathrm{W}_T-\mathrm{W}_s$ are still independent centered Gaussians,
say with variances $a_1,a_2>0$. Indeed the weight factors over the two
intervals and each factor is the exponential of a negative semidefinite
quadratic form. By \eqref{eq:split-det}, for $\lambda\geq0$,
\begin{equation}
\label{eq:bridge-tilt}
  \frac{\mathbb E \mathrm{e}^{-F-\lambda R^2}}{\mathbb E \mathrm{e}^{-F}}
  =\left(\frac{\mathbb E \mathrm{e}^{-F_1-\lambda \mathrm{W}_T^2}}
               {\mathbb E \mathrm{e}^{-F_1}}\right)^\beta
  =(1+2\lambda(a_1+a_2))^{-\beta/2}.
\end{equation}
The same calculation with separate endpoint weights shows that under
the tilt by $\mathrm{e}^{-F}$ the two lengths $\sqrt{X_s},\sqrt{Y_s}$ remain
independent with laws $\gamma_{\beta,a_1},\gamma_{\beta,a_2}$.

Now sample $C_\beta$ independently of the paths. The semigroup identity
\eqref{eq:gaussian-semigroup} gives exactly \eqref{eq:bridge-tilt} with
$R^2$ replaced by
\[
  X_s+Y_s+2\sqrt{X_sY_s}\,C_\beta.
\]
Varying $F$ and $\lambda$ proves equality of the joint laws with the
two paths by uniqueness of finite-dimensional Laplace transforms and
continuity. Since $X_sY_s>0$ almost surely at this fixed $s$, solving
for the cosine proves the claim.
\end{proof}

Thus one sample gives the Bessel--Kingman addition rule at each fixed
split with the same terminal length. The forms remain defined at
random times when a length vanishes and the cosine is undefined.
Equation~\eqref{eq:bridge-gram} recovers the inner product with the
terminal vector. The construction makes no such claim for
$\langle D_s,D_t\rangle$ with $0<s<t<T$. For example, in dimension
three the planar vectors $D_s,D_t,D_T$ have zero Gram determinant,
whereas $B_s,B_t,B_T$ are almost surely linearly independent. This
distinction is essential in view of Proposition~\ref{prop:gram}.

\subsection{Integrals of the squared radius and the Gram determinant}

The Pitman--Yor formulas also give a path observable for every $\beta>0$.
Let $Q=Q^{(\beta)}$, $\omega>0$ and $z=\omega T$. Then
\begin{equation}
\label{eq:pitman-yor-integral}
  \mathbb E\left[\left.
    \exp\left(-\frac{\omega^2}{2}\int_0^T Q_s\,\mathrm{d}s\right)
    \right| Q_T\right]
  =\left(\frac{z}{\sinh z}\right)^{\beta/2}
    \exp\left(-\frac{Q_T}{2T}(z\coth z-1)\right).
\end{equation}
Indeed, the joint transform of
\citet[Section~2, (2.k)]{PitmanYor1982} at initial value zero is
\[
  \mathbb E\exp\left(-\lambda Q_T-\frac{\omega^2}{2}\int_0^T Q_s\,\mathrm{d}s\right)
  =\left(\cosh z+\frac{2\lambda}{\omega}\sinh z\right)^{-\beta/2},
  \qquad \lambda\geq0.
\]
Multiplying the right side of \eqref{eq:pitman-yor-integral} by
$\mathrm{e}^{-\lambda Q_T}$ and integrating against the gamma law of $Q_T$
gives this transform, which proves the conditional formula by uniqueness.
For $\beta\geq1$, taking all $v_i=0$ in \eqref{eq:split-det} shows
that $(X_s)_{0\leq s\leq T}$ has the law of $Q$, with $X_T=R^2$.
Thus \eqref{eq:split-forms} gives a continuous version of the
conditional path law for $r\geq0$,
\[
  \operatorname{Law}\bigl((Q_s)_{0\leq s\leq T}\mid Q_T=r^2\bigr)
  =\operatorname{Law}\left(\left(
     (b_s+sr/T)^2+U_s^{(\beta-1)}\right)_{0\leq s\leq T}\right).
\]
For $0<\beta<1$ the transform \eqref{eq:pitman-yor-integral} still
holds for the squared Bessel process alone.

There is a second application specific to the coupling. For $\beta>1$
the integrated Gram determinant divided by the squared terminal length
has the law
\begin{equation}
\label{eq:bridge-area}
  \frac{1}{R^2}\int_0^T (X_sY_s-P_s^2)\,\mathrm{d}s
  =\int_0^T U_s^{(\beta-1)}\,\mathrm{d}s
  \ \overset{\mathrm{d}}{=}\ \frac{2T^2}{\pi^2}\sum_{j=1}^\infty\frac{G_j}{j^2},
\end{equation}
where the $G_j$ are independent $\operatorname{Gamma}((\beta-1)/2,1)$
variables. In the notation of \citet[Section~7.1, (137)]{PitmanYor2003}
this law is that of $T^2 S_{(\beta-1)/2}$. The first equality is
\eqref{eq:bridge-gram}. For the second,
apply \eqref{eq:pitman-yor-integral} in dimension $\beta-1$ at terminal
value zero. This evaluation uses weak continuity of the bridge laws
in the endpoint \citep[Section~5]{PitmanYor1982}, since the exponential
functional is bounded and continuous on nonnegative paths. The transform
at $\omega^2/2$ is therefore
\[
  \left(\frac{z}{\sinh z}\right)^{(\beta-1)/2}
  =\prod_{j=1}^\infty
    \left(1+\frac{z^2}{\pi^2j^2}\right)^{-(\beta-1)/2}
\]
by the product formula of Euler. This is the transform of the series, which has
finite mean $(\beta-1)T^2/6$. At $\beta=1$ the integral is zero.

\subsection{Inner products with fixed vectors by Gaussian regression}
\label{sec:regression}
\label{thm:regression}

We now replace the terminal time by several observation times.
The squared Bessel bridge in Theorem~\ref{thm:bridge-forms} describes
the squared distance to a line. To identify the law of the squared
distance to the span of several vectors, we use Gaussian regression.
We state the criterion for a general covariance kernel so that it
also applies to the Gaussian free fields in Section~\ref{sec:loops}.

Let $\xi=(\xi_x)_{x\in E}$ be a centered real Gaussian family with
covariance $G$. Choose $k\geq1$ distinct sites $P=(p_1,\ldots,p_k)$
with $C=G_{PP}$ positive definite. Suppose at least one further site
has positive conditional variance. With $\xi_P$ a column vector, put
\begin{equation}
\label{eq:regression-kernel}
  h_x=C^{-1}G_{Px},\qquad
  J(x,y)=G(x,y)-h_x^{\mathsf T}C h_y .
\end{equation}
The residual $\xi_x-h_x^{\mathsf T}\xi_P$ is independent of $\xi_P$
and has covariance kernel $J$. In particular $h_{p_j}=e_j$, the
$j$th coordinate vector, and $J(p_j,\cdot)=0$.

We ask for a field $D$ in $\mathbb R^{k+1}$ satisfying the following
identity for every $n\geq1$, $x_i\in E$, $u_i\in\mathbb R$ and
$v_i\in\mathbb R^k$,
\begin{equation}
\label{eq:fixed-transform}
  \mathbb E\exp\left(-\sum_{i=1}^n
    \left|u_iD_{x_i}+\sum_{j=1}^k v_{ij}D_{p_j}\right|^2\right)
   =\det(I_n+2K)^{-\beta/2},
  \qquad
  K=\operatorname{Cov}\bigl((u_i\xi_{x_i}+v_i^{\mathsf T}\xi_P)_{i=1}^n\bigr).
\end{equation}
Each square involves at most one site outside $P$. By polarization
and repeated tests this specifies the joint law of all lengths,
all inner products with the $k$ fixed vectors, and their Gram matrix.
The prescription leaves out inner products between two different
sites outside $P$.

\noindent\textbf{Theorem.}
For $0<\beta<k$, \eqref{eq:fixed-transform} is possible exactly for
integer $\beta$. For $\beta\geq k$ it is possible if and only if there
exists a nonnegative field $U$ on $E$ with the following transforms
for all finite lists $\mathbf x=(x_1,\ldots,x_n)$ and
$\Lambda=\operatorname{diag}(\lambda_1,\ldots,\lambda_n)\geq0$,
\begin{equation}
\label{eq:residual-transform}
  \mathbb E\exp\left(-\sum_i\lambda_i U_{x_i}\right)
   =\det(I_n+2\Lambda^{1/2}J_{\mathbf x}\Lambda^{1/2})^{-(\beta-k)/2},
   \qquad J_{\mathbf x}=(J(x_i,x_j))_{i,j=1}^n.
\end{equation}
Here $U=0$ for $\beta=k$. In every realization with $\beta\geq k$,
the squared distances to the span of the fixed vectors have this law
and are independent of their Gram matrix and of the coordinates of
the projections in the Gram--Schmidt frame of the fixed vectors.

\begin{proof}
Taking one extra site with positive conditional variance gives a
positive definite covariance matrix of order $k+1$. Every positive
semidefinite test on those sites is a sum of rank-one tests allowed
in \eqref{eq:fixed-transform}. Theorem~\ref{thm:wishart} excludes
noninteger $\beta<k$. For integers $1\leq\beta\leq k$, independent
copies of $\xi$ in the first $\beta$ coordinates and zeros elsewhere
give the required transform.

Suppose $\beta\geq k$. Write $V$ for the matrix with rows
$D_{p_j}^{\mathsf T}$ and $\mathrm{W}=VV^{\mathsf T}$. The tests on
$P$ alone prescribe the Wishart law of Theorem~\ref{thm:wishart}
with covariance $C$. In particular $\mathrm{W}$ is invertible almost surely
by \eqref{eq:bartlett}. For a list $\mathbf x$, let $Y$
have rows $D_{x_i}^{\mathsf T}-h_{x_i}^{\mathsf T}V$. For any real
$n\times k$ matrix $B$ put
\[
  A=I_n+2\Lambda^{1/2}J_{\mathbf x}\Lambda^{1/2},
  \qquad M=\Lambda^{1/2}A^{-1}\Lambda^{1/2}.
\]
We claim that \eqref{eq:fixed-transform} is equivalent, given the
prescribed law of $\mathrm{W}$, to
\begin{equation}
\label{eq:fixed-conditional}
  \mathbb E\left[\left.
    \exp\left(-\sum_i\lambda_i |(Y+BV)_{i,\cdot}|^2\right)
    \right|\mathrm{W}\right]
  =\det(A)^{-\beta/2}
    \exp\bigl(-\operatorname{Tr}(\mathrm{W}B^{\mathsf T}MB)\bigr).
\end{equation}
Indeed, multiply by $\exp(-\operatorname{Tr}(S\mathrm{W}))$ with
$S\geq0$ and take expectations. On the right this gives
\[
  \det(A)^{-\beta/2}
  \det\bigl(I_k+2C(S+B^{\mathsf T}MB)\bigr)^{-\beta/2}.
\]
For the scalar Gaussian family the corresponding transform is this
expression with $\beta=1$. To see it, condition on $\xi_P=z$.
The shifted residual has mean $Bz$ and covariance $J_{\mathbf x}$.
Gaussian integration gives
$\det(A)^{-1/2}\exp(-z^{\mathsf T}B^{\mathsf T}MBz)$, and integration
against $N(0,C)$ gives the second determinant. Raising the scalar
transform to the power $\beta$ is precisely \eqref{eq:fixed-transform}.
Uniqueness of the Laplace transform on symmetric matrices gives
\eqref{eq:fixed-conditional}. Conversely, use $\lambda_i=u_i^2$ and
$B_{i,\cdot}=h_{x_i}^{\mathsf T}+v_i^{\mathsf T}/u_i$ for $u_i\ne0$.
Rows with $u_i=0$ contribute only to $S$.

For sufficiency choose a square factor $L$ with
$LL^{\mathsf T}=\mathrm{W}$, for instance the Cholesky factor.
Independently of $\mathrm{W}$ take $k$ independent centered Gaussian
fields of covariance $J$, written together as $Z_x\in\mathbb R^k$,
and an independent field $U$ satisfying \eqref{eq:residual-transform}.
Set
\begin{equation}
\label{eq:fixed-construction}
  D_x=\bigl(L^{\mathsf T}h_x+Z_x,\sqrt{U_x}\bigr).
\end{equation}
At $P$ both fluctuations vanish, so $V=(L\ \ 0)$. Conditional on
$\mathrm{W}$, the first $k$ columns of $Y+BV$ are independent
Gaussian vectors with means given by the columns of $BL$.
They contribute the exponential in \eqref{eq:fixed-conditional}
and the factor $\det(A)^{-k/2}$. The last column supplies
$\det(A)^{-(\beta-k)/2}$, as desired.

For necessity take $\Lambda>0$ and integrate
\eqref{eq:fixed-conditional} over $B$ with respect to Lebesgue measure.
This step removes the components parallel to the rows of $V$.
Indeed, for a row $y$ and $\lambda>0$, completing the square gives
\[
  \int_{\mathbb R^k}\mathrm{e}^{-\lambda|y+b^{\mathsf T}V|^2}\,\mathrm{d}b
  =\frac{(\pi/\lambda)^{k/2}}{\sqrt{\det\mathrm{W}}}\,
     \mathrm{e}^{-\lambda|y\Pi|^2},
  \qquad \Pi=I_{k+1}-V^{\mathsf T}\mathrm{W}^{-1}V.
\]
Put $U_x=|\Pi D_x|^2$. Both integrals contain the factor
$\pi^{nk/2}(\det\mathrm{W})^{-n/2}$. After cancellation we obtain
\[
  (\det\Lambda)^{-k/2}
  \mathbb E\left[\left.\exp\left(-\sum_i\lambda_i U_{x_i}\right)
  \right|\mathrm{W}\right]
  =\det(A)^{-\beta/2}(\det M)^{-k/2}.
\]
We used Tonelli for the conditional law of the finite array given
$\mathrm{W}$. All factors are finite almost surely.
The identity $\det M=\det\Lambda/\det A$ gives
\eqref{eq:residual-transform} conditionally on $\mathrm{W}$.
Continuity allows zero weights. The conditional transform is
deterministic, giving independence from $\mathrm{W}$.

Finally let $L$ be the Cholesky factor of $\mathrm{W}$. The rows of
$L^{-1}V$ are the Gram--Schmidt frame in the order of $P$. The
coordinates $L^{-1}VD_x$ of the projection and the squared distance
$|D_x|^2-|L^{-1}VD_x|^2$ are both determined by the prescribed inner
products and lengths. Their joint law with $\mathrm{W}$ is unique
and can therefore be read from \eqref{eq:fixed-construction}.
There the coordinates are $L^{\mathsf T}h_x+Z_x$, and $U$ is independent
of the pair $(\mathrm{W},Z)$. This proves the full independence claim.
\end{proof}

The condition on $J$ is essential. For example, take $k<\beta<k+1$
and choose the $k$ observed variables to be independent standard
Gaussians. Independently of them let the three remaining variables
be $g_1,g_2,g_1+g_2$, where $g_1,g_2$ are independent standard
Gaussians. Suppose \eqref{eq:residual-transform} holds and denote the
three residual squares by $U_1,U_2,U_3$. Consider the matrix
\[
  \mathrm{W}_0=\begin{pmatrix}
  U_1 & (U_3-U_1-U_2)/2\\
  (U_3-U_1-U_2)/2 & U_2
  \end{pmatrix}.
\]
Putting $\delta=\beta-k$ gives
\[
  \mathbb E\mathrm{e}^{-\operatorname{Tr}(A\mathrm{W}_0)}
  =\det(I_2+2A)^{-\delta/2},\qquad
  A=\begin{pmatrix}\lambda_1+\lambda_3&\lambda_3\\
                    \lambda_3&\lambda_2+\lambda_3\end{pmatrix},
  \qquad \lambda_i>0.
\]
Indeed $\operatorname{Tr}(A\mathrm{W}_0)=\sum_i\lambda_iU_i$ and the
determinant reduces to order two by the scalar Gaussian calculation.
The gamma marginals give exponential moments near zero by the
H\"older inequality. Since these $A$ fill an open set, analyticity gives the
identity for every symmetric $A$ near zero. In particular
$v^{\mathsf T}\mathrm{W}_0v$ has law $|v|^2\chi_\delta^2$ for every
$v$. Taking a countable dense set of $v$ gives
$\mathrm{W}_0\geq0$ almost surely. Yet the moment calculation of
Theorem~\ref{thm:wishart} gives
$\mathbb E\det\mathrm{W}_0=\delta(\delta-1)<0$.

The obstruction persists for all sufficiently small independent
Gaussian perturbations of the third variable. Otherwise, along a
sequence of positive noise variances tending to zero, the gamma
marginals would give tightness of the three residual squares. Any
weak limit would satisfy the impossible transform above by continuity
of the determinant. Thus even a positive definite covariance matrix
need not suffice.

\subsection{Brownian motion at several observation times}
\label{cor:times}
\noindent\textbf{Corollary.}
Let $\xi$ be standard Brownian motion on $[0,T]$, with $T>0$, and
fix $0<t_1<\cdots<t_k\leq T$. A continuous path satisfying
\eqref{eq:fixed-transform} for $P=(t_1,\ldots,t_k)$ exists precisely
when $\beta$ is a positive integer or $\beta\geq k$.

\begin{proof}
Put $t_0=0$. The matrix $C_{ij}=\min(t_i,t_j)$ is positive definite
since consecutive increments have strictly positive variances.
On $[t_{j-1},t_j]$ the conditional mean of $\xi_s$ is
\[
  \frac{t_j-s}{t_j-t_{j-1}}\xi_{t_{j-1}}
  +\frac{s-t_{j-1}}{t_j-t_{j-1}}\xi_{t_j}.
\]
The centered residual on this interval is a Brownian bridge of
duration $t_j-t_{j-1}$. Indeed its covariance with each observed
value vanishes, and subtracting the linear interpolation gives the
bridge covariance in Section~\ref{subsec:pinned}. Different intervals
use independent increments. After $t_k$ the conditional mean is
$\xi_{t_k}$ and the residual is an independent Brownian motion
started at zero.

For $\beta\geq k$, concatenate independent squared Bessel bridges of
dimension $\beta-k$ from zero to zero on the successive intervals,
followed, if $t_k<T$, by an independent squared Bessel process of the
same dimension started at zero. The resulting continuous $U$ satisfies
\eqref{eq:residual-transform} by \eqref{eq:bridge-det} and its unpinned
version, since the residual covariance is block diagonal. Formula
\eqref{eq:fixed-construction} is continuous. The other cases follow
from Theorem~\ref{thm:regression} and the ordinary integer-dimensional
Brownian construction.
\end{proof}

For $k=1$ and $t_1=T$ this recovers \eqref{eq:split-forms} by writing
$uD_s+v(D_T-D_s)=(u-v)D_s+vD_T$. For $k=2$ and $\beta=5/2$ one
can retain inner products with both $D_{T/2}$ and $D_T$. The squared
distance to their span consists of two independent bridges of
dimension $1/2$. Adding a third fixed positive time and still allowing
one arbitrary time would require a Gram matrix of order four.

The interval construction works because each residual covariance is
that of a Brownian bridge or a Brownian motion. On a network the same
regression leads to a different question. Can we realize the residual
squared lengths from the Green matrix of a chain killed at the observed
sites?

\section{Markov loop soups and occupation fields}
\label{sec:loops}

A loop contributes the time it spends at each site. Summing these
times over a Poisson family of loops gives a field of nonnegative
random variables. The intensity of the family will play the role
of half the dimension. The key point for Theorem~\ref{thm:regression}
is that killing the chain at the fixed sites gives exactly the
conditional covariance required for the squared distances.

\subsection{The occupation field and its normalization}
\label{prop:loop}
Let $E$ be a finite set with symmetric conductances $c_{xy}=c_{yx}\geq0$
between distinct sites and killing rates $\kappa_x\geq0$. Assume that
each connected component contains a site with positive killing rate.
On $\mathbb R^E$ with counting measure define
\[
  (Af)(x)=\kappa_x f(x)+\sum_{y\ne x}c_{xy}(f(x)-f(y)),
  \qquad G=A^{-1}.
\]
Indeed $f^{\mathsf T}Af=\sum_x\kappa_x f(x)^2+
\sum_{\{x,y\}}c_{xy}(f(x)-f(y))^2$ is positive for $f\ne0$, with
each edge counted once. Let $X$ be the continuous-time chain with
generator $-A$ up to killing. Its transition matrix on $E$ is
$\mathrm{e}^{-tA}$ and $G=\int_0^\infty \mathrm{e}^{-tA}\,\mathrm{d}t$.
The centered Gaussian vector with covariance $G$ is the Gaussian
free field for this network.

On paths with duration $t$ and coinciding endpoints define the
rooted loop measure by
\begin{equation}
\label{eq:loop-measure}
  \mu(F)=\int_0^\infty\frac{\mathrm{d}t}{t}
  \sum_{x\in E}\mathbb E_x\left[
    F\bigl(t,(X_s)_{0\leq s\leq t}\bigr)\mathbf 1_{\{X_t=x\}}\right]
\end{equation}
for nonnegative measurable $F$. This measure includes paths which
make no jump. It is finite on every interval of durations bounded
away from zero. A \emph{loop soup} of intensity $\alpha>0$ is a
Poisson point process $\mathcal L_\alpha$ with intensity measure
$\alpha\mu$. For a loop $\ell$ of duration $t(\ell)$ put
\[
  \ell_x=\int_0^{t(\ell)}\mathbf 1_{\{\ell(s)=x\}}\,\mathrm{d}s,
  \qquad L_x^{(\alpha)}=\sum_{\ell\in\mathcal L_\alpha}\ell_x .
\]
Since $\operatorname{Tr}(\mathrm{e}^{-tA})\to |E|$ as $t\downarrow0$,
the soup contains infinitely many short loops almost surely for
nonempty $E$. The sum of the durations of all loops has mean
$\alpha\int_0^\infty\operatorname{Tr}(\mathrm{e}^{-tA})\,\mathrm{d}t
=\alpha\operatorname{Tr}G<\infty$.

\noindent\textbf{Proposition (occupation formula of Le Jan).}
For every $\beta>0$ the field $Q_x=2L_x^{(\beta/2)}$ satisfies
\begin{equation}
\label{eq:loop-det}
  \mathbb E\exp\left(-\sum_{x\in E}\lambda_x Q_x\right)
  =\det(I+2G\Lambda)^{-\beta/2},\qquad
  \Lambda=\operatorname{diag}(\lambda_x:x\in E)\geq0 .
\end{equation}
In particular $\sqrt{Q_x}\sim\gamma_{\beta,G(x,x)}$ and
$\operatorname{Cov}(Q_x,Q_y)=2\beta G(x,y)^2$.
For integer $\beta=d$ the field $Q$ has the law of the sum of the
pointwise squares of $d$ independent Gaussian free fields.

\begin{proof}
We give the finite-state calculation of \citet[Proposition~3]{LeJan2007}
in the time convention of \eqref{eq:loop-measure}. Killing at the
additional rates $2\lambda_x$ multiplies the path weight by
$\exp(-2\sum_x\lambda_x\ell_x)$. Summing diagonal transition probabilities
gives
\begin{align*}
 \mu\left(1-\exp\left(-2\sum_x\lambda_x\ell_x\right)\right)
 &=\int_0^\infty
 \frac{\operatorname{Tr}(\mathrm{e}^{-tA})-
       \operatorname{Tr}(\mathrm{e}^{-t(A+2\Lambda)})}{t}\,\mathrm{d}t\\
 &=\log\det(A+2\Lambda)-\log\det A .
\end{align*}
The integrand is bounded at zero and decays exponentially at infinity.
The last equality follows by summing
$\int_0^\infty(\mathrm{e}^{-at}-\mathrm{e}^{-bt})\,\mathrm{d}t/t
=\log(b/a)$ over the positive eigenvalues of the two matrices.
The Poisson exponential formula gives \eqref{eq:loop-det}. A single
nonzero weight gives the marginal law. Two derivatives of the logarithm
at zero give the covariance, and Gaussian integration gives the integer
case.
\end{proof}

Thus $Q/2$ is a permanental field of index $\beta/2$ and kernel $G$,
meaning that its transform is $\det(I+G\Lambda)^{-\beta/2}$ for
diagonal $\Lambda\geq0$. Superposition of independent loop soups adds
the dimensions. The restriction to diagonal tests is essential here.
Allowing all positive semidefinite tests on a full Gram matrix would
impose the restriction of Theorem~\ref{thm:wishart}.

\subsection{Killing at the observed sites}
\label{cor:network}
\noindent\textbf{Corollary.}
Fix $1\leq k<|E|$ sites as in Theorem~\ref{thm:regression} and take
$G=A^{-1}$ as above. For $\beta>0$ the joint law \eqref{eq:fixed-transform}
exists if and only if $\beta$ is an integer or $\beta\geq k$.
For $\beta>k$ the squared distance to the span of the fixed vectors
has the law of twice the occupation field of a loop soup of intensity
$(\beta-k)/2$ killed on entering $P$.

\begin{proof}
Write $F=E\setminus P$. Block inversion gives
\[
  J_{FF}=G_{FF}-G_{FP}G_{PP}^{-1}G_{PF}=(A_{FF})^{-1}.
\]
The principal block $A_{FF}$ retains the full diagonal of $A$.
Consequently the killing rate at $x\in F$ becomes
$\kappa_x+\sum_{p\in P}c_{xp}$. For $\beta>k$ apply \eqref{eq:loop-det}
on this network in dimension $\beta-k$ and extend the field by zero
on $P$. This gives \eqref{eq:residual-transform}, including repeated
sites by adding their weights. At $\beta=k$ use the empty soup.
Theorem~\ref{thm:regression} now gives both assertions.
\end{proof}

In particular the total squared length field in
\eqref{eq:fixed-construction} has the law of $2L^{(\beta/2)}$ on the
original network. This follows by taking all $v_i=0$. The construction
uses an independent soup on the killed network to obtain the residual
field. The equality for the total field is an equality in law.

\subsection{The integrated Gram determinant as a sum of loop durations}
\label{subsec:interval-loops}

We return to the bridge of Section~\ref{subsec:pinned} to see how
the two probabilistic constructions agree on an interval.
Use standard Brownian motion on $(0,T)$ killed at both endpoints,
with generator $\tfrac12\mathrm{d}^2/\mathrm{d}x^2$. If $p_t$ is its
transition density with respect to Lebesgue measure and
$\mathbb E^t_{x,x}$ denotes expectation under its bridge of duration
$t$ from $x$ to $x$, the analogue of \eqref{eq:loop-measure} is
\[
  \mu(F)=\int_0^\infty\frac{\mathrm{d}t}{t}
    \int_0^T p_t(x,x)\,\mathbb E^t_{x,x}[F]\,\mathrm{d}x .
\]
For $\alpha>0$ the occupation measure of the Poisson soup of intensity
$\alpha\mu$ has a continuous density $L^{(\alpha)}$, with
\begin{equation}
\label{eq:interval-soup}
  \int_0^T f(x)L_x^{(\alpha)}\,\mathrm{d}x
    =\sum_{\ell\in\mathcal L_\alpha}\int_0^{t(\ell)}
      f(\ell(s))\,\mathrm{d}s,\qquad
  L^{(\alpha)}\ \overset{\mathrm{d}}{=}\ U^{(2\alpha)}
\end{equation}
for bounded continuous $f$, by \citet[Proposition~4.6 and
Corollary~5.5]{Lupu2018}. The normalization follows from the Green
kernel. It is linear on either side of $y$, vanishes at the two
endpoints and has derivative jump $-2$ at $y$, hence
\[
  \int_0^\infty p_t(x,y)\,\mathrm{d}t
     =2\bigl(\min(x,y)-xy/T\bigr)=2k(x,y).
\]
Thus the factor two in \eqref{eq:bridge-det} is already in the
Green kernel of this Brownian motion. On the half-line with killing
at zero the kernel is $2\min(x,y)$ and the occupation density has
law $Q^{(2\alpha)}$. These two cases supply all the intervals in
Corollary~\ref{cor:times}, using independent soups and restricting
the half-line field to the final interval when needed.

For $\beta>1$, take $\alpha=(\beta-1)/2$ and use this occupation
density as the bridge in \eqref{eq:split-forms}, independently of
$R$ and $b$. For this coupling, \eqref{eq:bridge-gram} gives
\[
  \frac{1}{R^2}\int_0^T (X_sY_s-P_s^2)\,\mathrm{d}s
  =\sum_{\ell\in\mathcal L_\alpha}t(\ell)
  \qquad\text{almost surely}.
\]
We can now read the gamma series in \eqref{eq:bridge-area} directly
from the durations. The Dirichlet eigenvalues of the negative
generator are $\rho_j=\pi^2j^2/(2T^2)$, $j\geq1$. Integrating
$p_t(x,x)$ over $x$ gives the heat trace $\sum_j\mathrm{e}^{-\rho_j t}$,
so the durations form a Poisson point process of intensity
\[
  \alpha\sum_{j\geq1}\mathrm{e}^{-\rho_j t}\,\frac{\mathrm{d}t}{t}.
\]
Realize this process by superposing independent Poisson processes,
one per eigenvalue. The total duration for index $j$ has transform
at $\lambda\geq0$ equal to
\[
  \exp\left(-\alpha\int_0^\infty
     (1-\mathrm{e}^{-\lambda t})\mathrm{e}^{-\rho_jt}\,
       \frac{\mathrm{d}t}{t}\right)
   =(1+\lambda/\rho_j)^{-\alpha}.
\]
These independent gamma variables have summable means
$\alpha/\rho_j$, giving exactly \eqref{eq:bridge-area}.

\subsection{Two eigenvalues at every vertex}
\label{subsec:lupu}

What can occupation times tell us about eigenvalues? At matrix size
two, one Gaussian field supplies the trace and a loop soup supplies
the gap.

Following \citet[Section~5.2, Proposition~5.2]{Lupu2021}, take a
Gaussian free field $\varphi$ independent of a soup on $E$ of
intensity $\alpha=(\beta+1)/2$ and set
\[
  \lambda_\pm(x)=\frac{\varphi_x\pm\sqrt{2L_x^{(\alpha)}}}{\sqrt2},
  \qquad \beta>0.
\]
At a fixed vertex divide both eigenvalues by $\sqrt{G(x,x)}$.
In the orthogonal coordinates given by their sum and difference
divided by $\sqrt2$, the resulting pair has independent components
with laws $N(0,1)$ and $\chi_{\beta+1}$. Its ordered density is
therefore proportional to
\[
  \mathrm{e}^{-(u^2+v^2)/2}(u-v)^\beta\mathbf 1_{\{u>v\}}.
\]
The common field and soup specify the dependence between vertices.
Moreover $\lambda_+^2+\lambda_-^2=\varphi^2+2L^{(\alpha)}$
has the law of $2L^{(\alpha+1/2)}$ as a field by superposition.
This recovers the effective dimension $2+\beta$ for the two
eigenvalues in Section~\ref{sec:dunkl}.

\subsection{Loop intensities and independent chi variables}
\label{sec:matrices}
\label{prop:dirichlet}

The connection with random matrices extends to the individual
entries of the tridiagonal and bidiagonal models below. Consider a
single site with killing rate one. By \eqref{eq:loop-det} the square
root of twice its occupation time at intensity $a/2$ has law $\chi_a$.
On a set of such sites with no edges, the occupation times are
independent. Superposing independent soups at one site gives the
following addition rule.

For independent variables $U\sim\chi_a$ and $V\sim\chi_b$, where
$a,b>0$, gamma convolution gives
\begin{equation}
\label{eq:chi-additivity}
  U^2+V^2\sim\operatorname{Gamma}((a+b)/2,2),
  \qquad \sqrt{U^2+V^2}\sim\chi_{a+b}.
\end{equation}
This identity concerns addition of squared independent radii, not the
radial convolution of Section~\ref{sec:hypergroup}.

More generally, if $R_1,\ldots,R_n$ are independent $\chi_\beta$
variables and $S=\sum_{j=1}^nR_j^2$, then
\begin{equation}
\label{eq:dirichlet}
  \sqrt S\sim\chi_{n\beta},\qquad
  \left(\frac{R_1^2}{S},\ldots,\frac{R_n^2}{S}\right)
  \sim\operatorname{Dirichlet}(\beta/2,\ldots,\beta/2),
\end{equation}
and the displayed vector is independent of $S$.
To check this, set $y_j=sp_j$ in the product gamma density, with
$p_n=1-\sum_{j<n}p_j$. The Jacobian is $s^{n-1}$, and the transformed
density factors into a gamma density of shape $n\beta/2$ and the
Dirichlet density
\[
  \frac{\Gamma(n\beta/2)}{\Gamma(\beta/2)^n}
  \prod_{j=1}^np_j^{\beta/2-1}
\]
on the open simplex, with respect to $\mathrm{d}p_1\cdots \mathrm{d}p_{n-1}$.
The case $n=1$ is interpreted as the point mass at $(1)$.
These are ordinary probability laws for every $\beta>0$.

\subsection{Hermite and Laguerre matrix models}
\label{subsec:matrix-models}

We use the spectral identifications of
\citet[Theorems~2.12 and~3.4]{DumitriuEdelman2002} with the following
normalizations. In both models, diagonal indices range
over $1\leq j\leq n$, and subdiagonal indices over $1\leq j<n$.

For $n\geq1$ and $\beta>0$, let $T$ be real symmetric tridiagonal,
with independent diagonal and subdiagonal variables
\begin{equation}
\label{eq:hermite-matrix}
  T_{jj}\sim N(0,1),\qquad
  T_{j,j+1}=T_{j+1,j}\sim2^{-1/2}\chi_{\beta(n-j)}.
\end{equation}
Its eigenvalues, labeled by an independent uniform permutation, have
density on $\mathbb R^n$ proportional to
\begin{equation}
\label{eq:hermite-density}
  \exp\left(-\frac12\sum_{j=1}^n\lambda_j^2\right)
  \prod_{i<j}|\lambda_i-\lambda_j|^\beta.
\end{equation}

For $a>-1$, let $B$ be lower bidiagonal with mutually independent
nonzero entries
\begin{equation}
\label{eq:laguerre-matrix}
  B_{jj}\sim\chi_{2(a+1)+\beta(n-j)},\qquad
  B_{j+1,j}\sim\chi_{\beta(n-j)}.
\end{equation}
The eigenvalues of $BB^{\mathsf T}$, labeled in the same way, have
density on $(0,\infty)^n$ proportional to
\begin{equation}
\label{eq:laguerre-density}
  \exp\left(-\frac12\sum_{j=1}^n\lambda_j\right)
  \prod_{j=1}^n\lambda_j^a
  \prod_{i<j}|\lambda_i-\lambda_j|^\beta.
\end{equation}
All degrees of freedom in \eqref{eq:laguerre-matrix} are positive.
The parameter $a$ here is the exponent at the origin. It equals the
Laguerre parameter of \citet{DumitriuEdelman2002} minus
$1+\beta(n-1)/2$.

Thus we can sample the chi variables in both models using independent
occupation times on isolated sites. This gives a direct check on the
two-eigenvalue case in Section~\ref{subsec:lupu}. For $n=2$ the gap
between the eigenvalues of $T$, divided by $\sqrt2$, is
\[
  \sqrt{\bigl((T_{11}-T_{22})/\sqrt2\bigr)^2+2T_{12}^2}
  \ \overset{\mathrm{d}}{=}\ \chi_{\beta+1}
\]
by \eqref{eq:chi-additivity}. It is independent of
$(T_{11}+T_{22})/\sqrt2$. This identifies the law at a single vertex.
The common soup in Section~\ref{subsec:lupu} also specifies the
dependence across vertices. Sampling the entries of these real
matrices gives no change of variables from a matrix of ghosts and
hence no derivation of the proposed Jacobians.

\subsection{Effective dimension of the Hermite spectrum}
\label{sec:dunkl}

The identity $\operatorname{Tr}(T^2)=\sum_j T_{jj}^2+
2\sum_{j<n}T_{j,j+1}^2$ adds the degrees of freedom of the independent
squares in \eqref{eq:hermite-matrix}. We can read the same dimension
from the eigenvalue density by viewing it as a Dunkl Gaussian.
For the type-$A_{n-1}$ permutation action on $\mathbb R^n$ with
nonnegative multiplicity $k=\beta/2$, its Gaussian measure, in the
variance convention used here, is
\begin{equation}
\label{eq:dunkl-gaussian}
  \nu_{n,\beta}(\mathrm{d}x)
  =\frac1Z \mathrm{e}^{-|x|^2/2}w_\beta(x)\,\mathrm{d}x,
  \qquad w_\beta(x)=\prod_{i<j}|x_i-x_j|^\beta.
\end{equation}
This theory provides differential--difference operators, generalized
Hermite polynomials, and a positive heat semigroup
\citep[Sections~2--4]{Roesler2003}.

The effective radial dimension in \eqref{eq:dunkl-gaussian} is obtained
without any special-function argument. The weight is homogeneous of degree
\[
  h=\frac{\beta n(n-1)}2,
\]
so ordinary polar coordinates give
\begin{equation}
\label{eq:dunkl-radius}
  |X|\sim\chi_D,\qquad D=n+\frac{\beta n(n-1)}2.
\end{equation}
Indeed, writing $x=r\theta$ factors the unnormalized measure into
\[
  \mathrm{e}^{-r^2/2}r^{n-1+h}\,\mathrm{d}r\,w_\beta(\theta)\,\mathrm{d}\omega(\theta),
\]
where $\omega$ is surface measure. Its angular integral is finite and
strictly positive. Thus the normalized radial factor is
$\gamma_{D,1}$. For $n=1$ the same conclusion is simply the
one-dimensional Gaussian calculation.

One can also see $D$ in the radial differential operator. Away from
the hyperplanes $x_i=x_j$, write
\[
  T_i f(x)=\partial_i f(x)+\frac\beta2\sum_{j\ne i}
        \frac{f(x)-f(s_{ij}x)}{x_i-x_j},
\]
where $s_{ij}$ exchanges coordinates $i$ and $j$. For a smooth radial
function $f(x)=g(|x|)$, direct calculation gives, for $r=|x|>0$,
\begin{equation}
\label{eq:dunkl-radial-operator}
  \sum_{i=1}^nT_i^2f(x)
  =g''(r)+\frac{D-1}{r}g'(r).
\end{equation}
To check the additional term, first $T_if=g'(r)x_i/r$. For each
$j\ne i$, exchanging $x_i,x_j$ changes this last function by
$g'(r)(x_i-x_j)/r$. The reflection contributions therefore sum to
$\beta n(n-1)g'(r)/(2r)$, in addition to the ordinary radial Laplacian.

The support of \eqref{eq:dunkl-gaussian} is all of $\mathbb R^n$,
of Hausdorff dimension $n$. The parameter $D$ measures the degree
of homogeneity of the weighted volume. It includes the contribution
of the center-of-mass direction, which would disappear on the
sum-zero hyperplane. The density also coincides with the spectral
density \eqref{eq:hermite-density}. Both interpretations use $n$
real variables even when $D$ is nonintegral.

\subsection{A continuous field on the Sierpi\'nski gasket}
\label{thm:gasket}

We return to the spatial dependence of the occupation field.
The Sierpi\'nski gasket provides a setting in which the graph
approximation can be handled explicitly. Let $K$ be the gasket in an
equilateral triangle of side one with corners $q_1,q_2,q_3$. The cells of level $m$
are the images of $K$ by compositions of $m$ maps
$x\mapsto(x+q_i)/2$. Write $V_m$ for their vertices, join the three
vertices of each cell, and put $V_*=\bigcup_{m\geq0}V_m$.
Set $f=0$ on $V_0$. With the usual normalization of
\citet[Chapter~2]{Kigami2001}, let
\begin{equation}
\label{eq:gasket-energy}
  f^{\mathsf T}A_m f
  =\left(\frac53\right)^m\sum_{\{x,y\}\text{ edge of level }m}
      (f(x)-f(y))^2,\qquad m\geq1.
\end{equation}
Here $A_m$ acts on $V_m\setminus V_0$, so edges to $V_0$ give killing.
Extend $G_m=A_m^{-1}$ by zero on the boundary.

\noindent\textbf{Theorem.}
The kernels $G_m$ are restrictions of a continuous kernel $G$ on
$K\times K$. For every $\beta>0$ there is a continuous nonnegative
field $Q$ on $K$, zero on $V_0$, whose restriction to every $V_m$
has the law of twice the occupation field of the soup of intensity
$\beta/2$ for $A_m$. For any $k\geq1$ distinct sites in $K\setminus V_0$,
a continuous field satisfying \eqref{eq:fixed-transform} for this
kernel exists if and only if $\beta$ is a positive integer or
$\beta\geq k$.

\begin{proof}
We first verify consistency. In one triangle with corner values
$a,b,c$, minimizing the sum of squared edge differences on the three
smaller triangles gives $(2a+2b+c)/5$ at the midpoint between $a$
and $b$, and cyclic permutations at the other two midpoints. Indeed
these values are the averages of their four neighbors. Substitution
gives the minimum
\[
  \frac35\bigl((a-b)^2+(b-c)^2+(c-a)^2\bigr).
\]
Thus minimizing the energy at level $m+1$ over the new values gives
exactly \eqref{eq:gasket-energy}. Equivalently, the Schur complement
on the old vertices is $A_m$, so $G_{m+1}|_{V_m\times V_m}=G_m$.
The transforms \eqref{eq:loop-det} agree on old vertices by setting
the other weights to zero. This gives a field on the countable set
$V_*$ by consistency of its finite-dimensional laws.

For continuity, let $\xi$ be a centered Gaussian field on $V_*$ with
this common covariance $G$. On each edge of level $m$,
\begin{equation}
\label{eq:gasket-resistance}
  \mathbb E(\xi_x-\xi_y)^2
  =\sup_{f^{\mathsf T}A_m f\leq1}|f(x)-f(y)|^2
  \leq (3/5)^m .
\end{equation}
The equality follows by Cauchy--Schwarz in the energy scalar product.
Each new vertex is adjacent to an old one, so the triangle inequality
in $L^2$ gives $\sup_{x\in V_*}\|\xi_x\|_2\leq\sum_{m\geq1}(3/5)^{m/2}$.
Interpolate the vertex values affinely on each triangle and restrict
to $K$. Two successive interpolants differ in supremum of the $L^2$
norms by at most $(3/5)^{(m+1)/2}$, by checking the new midpoints.
Uniform convergence in $L^2$ gives a continuous extension of $G$
to all pairs of points of the gasket.

Every finite restriction of $G$ off $V_0$ is positive definite.
Indeed, for distinct points $x_i$ choose a level so fine that the
cells meeting different points have disjoint vertex sets and avoid
the boundary. Prescribe arbitrary values $a_i$ on all vertices of the
cells containing $x_i$, set the remaining values to zero, and extend
by successive energy minimization. Each selected cell stays constant
and the energies stay equal to a finite number $M$. Applying the
energy Cauchy--Schwarz inequality to finer vertices approaching $x_i$
and passing to the limit gives
\[
  \left|\sum_i b_i a_i\right|^2
  \leq M\sum_{i,j} b_i b_j G(x_i,x_j).
\]
Taking $a_i=b_i$ proves the assertion. Moreover the inverse of each
such restriction is a network matrix. For vertices this follows by
eliminating one vertex $z$ at a time. The Schur complement adds
$c_{xz}c_{zy}/A_{zz}$ to the conductance between remaining sites $x,y$
and $c_{xz}\kappa_z/A_{zz}$ to the killing at $x$. For arbitrary points
approximate by vertices and use continuity of inversion. Nonpositive
off-diagonal entries and nonnegative row sums persist in the limit.

It remains to pass from the laws to continuous samples. For any
integer $p\geq1$, on level $m$ edges,
\begin{equation}
\label{eq:gasket-moments}
  \mathbb E|Q_x-Q_y|^{2p}\leq C_{p,\beta}(3/5)^{mp}.
\end{equation}
For integer dimension this follows by writing each difference of
squares as $(\xi_x-\xi_y)(\xi_x+\xi_y)$, using Cauchy--Schwarz,
Gaussian moments and \eqref{eq:gasket-resistance}. For fixed $x,y$
the left side is a polynomial in $\beta$ of degree at most $2p$ by
differentiating \eqref{eq:loop-det} at zero. The gamma marginals ensure
finiteness of all mixed moments. Interpolation at $1,\ldots,2p+1$
now gives the stated uniform bound.

There are at most $3^{m+1}$ edges. Choose $\sqrt{3/5}<a<1$ and then
$p$ such that $3(3/(5a^2))^p<1$. By the union bound and
Borel--Cantelli, almost surely every edge difference is at most $a^m$
in absolute value for all sufficiently large $m$. The successive
affine interpolants of $Q$ thus differ uniformly by at most $a^{m+1}$
eventually, and yield a continuous extension. Bounded convergence
extends the transforms to arbitrary sites in $K$.

Finally, on any finite set in $K\setminus(V_0\cup P)$, the conditional
kernel $J$ in \eqref{eq:regression-kernel} is the Green matrix obtained
by killing at $P$ in the network on the union of this set and $P$.
Extend $J$ by zero at $V_0\cup P$. For $\beta\geq k$ this gives
consistent laws \eqref{eq:residual-transform} on $V_*$.
Conditioning reduces every Gaussian increment variance, so
\eqref{eq:gasket-resistance} remains an upper bound for $J$. The same
moment estimate and affine interpolation give a continuous $U$.
By continuity of $J$ its transforms hold on all of $K$, in particular
$U_{p_j}=0$ almost surely even when $p_j\notin V_*$. Gaussian moments
give the same continuity argument for the fields with covariance $J$
or $G$. Since $h_x$ is continuous in $x$, \eqref{eq:fixed-construction}
now gives sufficiency for $\beta\geq k$. For smaller integer dimensions
take independent continuous Gaussian copies. Necessity follows from
Theorem~\ref{thm:regression}.
\end{proof}

The compatibility just proved concerns occupation fields in law.
It requires no identification of individual loops at different levels.
Here the gasket indexes the field and has fixed Hausdorff dimension
$\log 3/\log 2$. At each $x\notin V_0$ the normalized length
$\sqrt{Q_x/G(x,x)}$ has law $\chi_\beta$ for every $\beta>0$.

\subsection{The dimension of the index set and the dimension of a value}
\label{sec:fields}

The gasket brings us back to the geometric question in
Section~\ref{sec:cones}. We need to distinguish the set indexing a
field from the support of a value. For a sigma-finite measure space
$(F,\mu)$, an isonormal Gaussian family on
$L^2(F,\mu)$ is a centered jointly Gaussian family satisfying
\[
  \mathbb E[\mathrm{W}(f)\mathrm{W}(g)]=\int_F f(x)g(x)\,\mu(\mathrm{d}x).
\]
It is not, in general, a random function $x\mapsto \mathrm{W}(x)$. Given a
nonnegative self-adjoint operator $A$ and $s>0$, restrict to the
orthogonal complement of its kernel and define $A^{-s}$ by spectral
calculus. Then $X(f)=\mathrm{W}(A^{-s}f)$ is a Gaussian family on the domain
of $A^{-s}$. Regularity and pointwise evaluation require additional
estimates.

\citet{BaudoinLacaux2022} develop such constructions using the
Laplacian on the Sierpi\'nski gasket and related fractals. Here the
fractal indexes the field. A finite collection of pointwise values,
when defined, is an ordinary Gaussian vector. In the cone construction
the fractal instead supports the law of a single value. The Gaussian
weight in \eqref{eq:cone-gaussian} only uses distance from the vertex.
Identifying this law with a heat kernel would require a choice of
diffusion and a proof of the identification.

Theorem~\ref{thm:gasket} makes the two dimensions particularly easy
to separate. Keep the gasket and its energy fixed. Changing the loop
intensity changes the chi parameter at each interior point, while the
index set always has Hausdorff dimension $\log 3/\log 2$. At intensity
$3/4$, for instance, Theorem~\ref{thm:gasket} and \eqref{eq:loop-det}
give, for $x,y\in K\setminus V_0$,
\[
  \sqrt{Q_x/G(x,x)}\sim\chi_{3/2},\qquad
  \operatorname{Cov}(Q_x,Q_y)=3G(x,y)^2.
\]
The normalized length has the same law as the radius on the cone of
dimension $3/2$. The energy on the gasket also specifies the dependence
between lengths at different points. At any one fixed interior point
we can retain the inner products of its vector with all the others.
Testing against two fixed points and allowing a third would prescribe
a Gram matrix of order three. After congruence by the inverse square
root of the Green matrix, the continued expectation of its squared
determinant would be $-315/64$ by Proposition~\ref{prop:gram}.

Thus the three routes give different answers to the question posed by
the three ghosts in Section~\ref{sec:scope}. The cone gives the law of
a single length. The bridge keeps one sum common to all splits.
The loop soup couples lengths at many sites. None provides the joint
Gaussian moments of all six squared lengths in that example. The
obstruction concerns the choice of observables, even when no sampling
of the ghosts is required. We make no claim of novelty for the
constructions collected here.

{\footnotesize
\bibliographystyle{abbrvnat}
\bibliography{ghosts_and_shadows}

@article{BaudoinLacaux2022,
  author = {Baudoin, F. and Lacaux, C.},
  title = {Fractional {Gaussian} fields on the {Sierpi\'nski} gasket and related fractals},
  journal = {J. Anal. Math.},
  year = {2022},
  volume = {146},
  pages = {719--739},
  note = {arXiv:2003.04408},
  Xdoi = {10.1007/s11854-022-0211-x},
  Xurl = {https://arxiv.org/abs/2003.04408}
}

@article{DumitriuEdelman2002,
  author = {Dumitriu, I. and Edelman, A.},
  title = {Matrix models for beta ensembles},
  journal = {J. Math. Phys.},
  year = {2002},
  volume = {43},
  number = {11},
  pages = {5830--5847},
  note = {arXiv:math-ph/0206043},
  Xdoi = {10.1063/1.1507823},
  Xurl = {https://arxiv.org/abs/math-ph/0206043}
}

@misc{Edelman2009,
  author = {Edelman, A.},
  title = {The random matrix technique of ghosts and shadows},
  howpublished = {Conference note, 6~pp.},
  month = {22~November},
  year = {2009},
  Xurl = {https://math.mit.edu/~edelman/publications/random_matrix_technique.pdf}
}

@article{Kingman1963,
  author = {Kingman, J. F. C.},
  title = {Random walks with spherical symmetry},
  journal = {Acta Math.},
  volume = {109},
  year = {1963},
  pages = {11--53},
  Xdoi = {10.1007/BF02391808}
}

@misc{Matysiak2016,
  author = {Matysiak, W.},
  title = {Hypergroups and quantum {Bessel} processes of non-integer dimensions},
  year = {2016},
  note = {arXiv:1611.04819, with corrections to the published version},
  Xdoi = {10.1007/s10959-016-0688-2},
  Xurl = {https://arxiv.org/abs/1611.04819}
}

@article{Pitman1975,
  author = {Pitman, J. W.},
  title = {One-dimensional {Brownian} motion and the three-dimensional {Bessel} process},
  journal = {Adv. Appl. Probab.},
  year = {1975},
  volume = {7},
  number = {3},
  pages = {511--526},
  Xdoi = {10.2307/1426125}
}

@article{PitmanWinkel2018,
  author = {Pitman, J. and Winkel, M.},
  title = {Squared {Bessel} processes of positive and negative dimension embedded
           in {Brownian} local times},
  journal = {Electron. Commun. Probab.},
  year = {2018},
  volume = {23},
  number = {74},
  pages = {1--13},
  note = {arXiv:1804.07316},
  Xdoi = {10.1214/18-ECP174},
  Xurl = {https://arxiv.org/abs/1804.07316}
}

@article{PitmanYor1982,
  author = {Pitman, J. and Yor, M.},
  title = {A decomposition of {Bessel} bridges},
  journal = {Z. Wahrscheinlichkeitstheorie verw. Gebiete},
  volume = {59},
  year = {1982},
  pages = {425--457},
  Xdoi = {10.1007/BF00532802}
}

@article{PitmanYor2003,
  author = {Pitman, J. and Yor, M.},
  title = {Infinitely divisible laws associated with hyperbolic functions},
  journal = {Canad. J. Math.},
  volume = {55},
  number = {2},
  year = {2003},
  pages = {292--330},
  Xdoi = {10.4153/CJM-2003-014-x}
}

@incollection{Roesler2003,
  author = {R{\"o}sler, M.},
  title = {{Dunkl} operators: theory and applications},
  editor = {Koelink, E. and Van Assche, W.},
  booktitle = {Orthogonal Polynomials and Special Functions},
  series = {Lecture Notes in Math.},
  volume = {1817},
  publisher = {Springer},
  year = {2003},
  pages = {93--135},
  note = {arXiv:math/0210366},
  Xdoi = {10.1007/3-540-44945-0_3},
  Xurl = {https://arxiv.org/abs/math/0210366}
}

@article{Roesler2007,
  author = {R{\"o}sler, M.},
  title = {{Bessel} convolutions on matrix cones},
  journal = {Compos. Math.},
  volume = {143},
  number = {3},
  year = {2007},
  pages = {749--779},
  Xdoi = {10.1112/S0010437X06002594}
}

@article{ShigaWatanabe1973,
  author = {Shiga, T. and Watanabe, S.},
  title = {{Bessel} diffusions as a one-parameter family of diffusion processes},
  journal = {Z. Wahrscheinlichkeitstheorie verw. Gebiete},
  volume = {27},
  year = {1973},
  pages = {37--46},
  Xdoi = {10.1007/BF00736006}
}

@article{Bartlett1934,
  author = {Bartlett, M. S.},
  title = {On the theory of statistical regression},
  journal = {Proc. Roy. Soc. Edinburgh},
  volume = {53},
  year = {1934},
  pages = {260--283},
  Xdoi = {10.1017/S0370164600015637}
}

@article{Gindikin1975,
  author = {Gindikin, S. G.},
  title = {Invariant generalized functions in homogeneous domains},
  journal = {Funct. Anal. Appl.},
  volume = {9},
  number = {1},
  year = {1975},
  pages = {50--52},
  Xdoi = {10.1007/BF01078179}
}

@book{Kigami2001,
  author = {Kigami, J.},
  title = {Analysis on Fractals},
  series = {Cambridge Tracts in Mathematics},
  volume = {143},
  publisher = {Cambridge University Press},
  year = {2001},
  Xdoi = {10.1017/CBO9780511470943},
  Xisbn = {9780521793216}
}

@misc{LeJan2007,
  author = {Le Jan, Y.},
  title = {{Markov} loops, determinants and {Gaussian} fields},
  year = {2007},
  note = {arXiv:math/0612112v4},
  Xurl = {https://arxiv.org/abs/math/0612112}
}

@book{Lupu2018,
  author = {Lupu, T.},
  title = {{Poisson} ensembles of loops of one-dimensional diffusions},
  series = {M\'em. Soc. Math. Fr. (N.S.)},
  volume = {158},
  publisher = {Soci\'et\'e Math\'ematique de France},
  year = {2018},
  note = {arXiv:1302.3773},
  Xdoi = {10.24033/msmf.466},
  Xisbn = {978-2-85629-891-6},
  Xurl = {https://arxiv.org/abs/1302.3773}
}

@article{Lupu2021,
  author = {Lupu, T.},
  title = {Isomorphisms of {$\beta$}-{Dyson}'s {Brownian} motion with
           {Brownian} local time},
  journal = {Electron. J. Probab.},
  volume = {26},
  number = {126},
  year = {2021},
  pages = {1--31},
  note = {arXiv:2009.03026},
  Xdoi = {10.1214/21-EJP697},
  Xurl = {https://arxiv.org/abs/2009.03026}
}

@misc{Mayerhofer2010,
  author = {Mayerhofer, E.},
  title = {On the parameter domain of {Wishart} distributions and their
           infinite divisibility},
  year = {2010},
  note = {arXiv:1009.3708},
  Xurl = {https://arxiv.org/abs/1009.3708}
}
}

\end{document}